\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=2.5cm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amssymb}
\usepackage{newunicodechar}
\newunicodechar{‖}{\ensuremath{\|}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{²}{\ensuremath{^{2}}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{·}{\ensuremath{\cdot}}
\newunicodechar{≥}{\ensuremath{\ge}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{≡}{\ensuremath{\equiv}}
\newunicodechar{³}{\ensuremath{^{3}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{⁶}{\ensuremath{^{6}}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{⌊}{\ensuremath{\lfloor}}
\newunicodechar{⌋}{\ensuremath{\rfloor}}
\newunicodechar{∤}{\ensuremath{\nmid}}
\newunicodechar{ᵀ}{\ensuremath{^{\mathsf{T}}}}
\newunicodechar{⊥}{\ensuremath{\perp}}
\newunicodechar{∎}{\ensuremath{\blacksquare}}
\newunicodechar{±}{\ensuremath{\pm}}
\newunicodechar{Π}{\ensuremath{\Pi}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{𝒮}{\ensuremath{\mathcal{S}}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{ρ}{\ensuremath{\rho}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{Λ}{\ensuremath{\Lambda}}
\newunicodechar{₀}{\ensuremath{_{0}}}
\newunicodechar{⁻}{\ensuremath{^{-}}}
\newunicodechar{¹}{\ensuremath{^{1}}}
\newunicodechar{₁}{\ensuremath{_{1}}}
\newunicodechar{⁵}{\ensuremath{^{5}}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{𝟏}{\ensuremath{\mathbf{1}}}
\newunicodechar{ℓ}{\ensuremath{\ell}}
\newunicodechar{⌈}{\ensuremath{\lceil}}
\newunicodechar{⌉}{\ensuremath{\rceil}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⁴}{\ensuremath{^{4}}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{𝒫}{\ensuremath{\mathcal{P}}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{₉}{\ensuremath{_{9}}}
\newunicodechar{∖}{\ensuremath{\setminus}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{⪯}{\ensuremath{\preceq}}
\newunicodechar{∣}{\ensuremath{\mid}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ₙ}{\ensuremath{_{n}}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⇐}{\ensuremath{\Leftarrow}}
\newunicodechar{⁹}{\ensuremath{^{9}}}
\newunicodechar{≢}{\ensuremath{\not\equiv}}
\newunicodechar{⋯}{\ensuremath{\cdots}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{§}{\S}
\newunicodechar{…}{\ldots}
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\newunicodechar{’}{'}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Time Forge: Certifiable Time Selection for Six and Seven Lonely Runners},
  pdfauthor={Chin Sook Ling~Independent researcher, Shah Alam, Selangor, Malaysia~},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Time Forge: Certifiable Time Selection for Six and Seven Lonely
Runners}
\author{Chin Sook Ling\\ \small Independent researcher, Shah Alam, Selangor, Malaysia\\ \small\texttt{tuzi.sookling.chin@proton.me}}
\date{Hexagon citation revision $\cdot$ 28 December 2026 $\cdot$ Based on Zenodo Version 1.1 (17 December 2026) $\cdot$ Original manuscript 7 December 2026\\ \small Cross-posted from Zenodo, version 1.1: \url{https://doi.org/10.5281/zenodo.25310792}}

\begin{document}
\maketitle

\subsection{Abstract}\label{abstract}

For N ∈ \{6, 7\} runners on a unit circle, we give exact-arithmetic
algorithms that take N − 1 nonzero integer relative speeds and return a
rational time t = a/D at which every other runner is at circular
distance at least 1/N from the reference runner. The output can be
verified using integer arithmetic. A general-N terminal formula remains
open. For six runners, the selector (A49-T01) uses a finite mask table,
lattice rounding, and exact phase polygons. For seven runners, the
selector (C45) combines recursive lattice rounding, a complete
rank-three phase-layer procedure with a uniform bound on the number of
lattice lines, and fixed-denominator certificates. Section 6 identifies
the reference software and replay material by SHA-256 and documents a
recursion limit in the original six-runner implementation and an
iterative repair.

\subsection{1. Introduction}\label{introduction}

Let N count all runners, including the reference runner, on a circle of
circumference 1. Subtracting the reference runner's speed leaves n = N −
1 nonzero relative speeds u = (u₁, \ldots, uₙ). Write ‖x‖ for the
distance from x to the nearest integer and Δ\_u(t) = min\_i ‖u\_i t‖.
The Lonely Runner Conjecture asserts the existence of a time with
Δ\_u(t) ≥ 1/N. The vector (1, 2, \ldots, n) attains this bound.

Existence for six and seven runners was established by Bohman, Holzman
and Kleitman (BHK01) and Barajas and Serra (BS08). Section 7 discusses
subsequent results and earlier algorithms for finding lonely times.

We give time-selection algorithms for six and seven runners covering all
nonzero integer relative-speed inputs in an exact-arithmetic model. We
supply integer-checkable witnesses, version-locked implementations and
materials for reproducing the computations. Theorem 1 states the
guarantee. Sections 3 and 4 describe the two selectors. Section 5 gives
the integer acceptance test. Section 6 documents the replay and its
independent checks. For the equal-spacing branch in Section 4, C45
returns t = 1/(7d) when the six speeds passed to it are d(1, 2, 3, 4, 5,
6). The replay in Section 6 also gives pair-sum certificates of the form
t = a/(\textbar u\_i\textbar{} + \textbar u\_j\textbar) with i ≠ j.

We write the returned rational time as t = a/D, where a, D ∈ ℤ and 0
\textless{} a \textless{} D. Write r\_i = a u\_i mod D for the least
nonnegative residue and b\_i = min(r\_i, D − r\_i). The conditions for
safety and strict safety are N b\_i ≥ D and N b\_i \textgreater{} D,
respectively, for every i.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{2. Problem statement and main
theorem}\label{problem-statement-and-main-theorem}

Let N denote the total number of runners, including the reference
runner. Write n = N − 1 and let u = (u\_1, \ldots, u\_n) be the vector
of relative speeds, with each u\_i a nonzero integer. For x ∈ ℝ, write
‖x‖ = min\_\{k∈ℤ\} \textbar x − k\textbar. Define the minimum circular
separation at time t by

Δ\_u(t) = min\_\{1≤i≤n\} ‖u\_i t‖.

We call t \textbf{safe} when Δ\_u(t) ≥ 1/N, and \textbf{strictly safe}
when Δ\_u(t) \textgreater{} 1/N. The input is an n-tuple, so the
interface accepts permutations, signed speeds, and repeated absolute
values.

\textbf{Terms.} - For a time a/D, the \textbf{folded residue} of a speed
u\_i is b\_i = min(r\_i, D − r\_i) with r\_i = a u\_i mod D (§5). - In a
fixed-denominator certificate, a \textbf{word} is one tuple of
normalised speed residues that the certificate checks. A \textbf{miss}
is a word with no admissible numerator. - Saturated lattices, covolume,
relation lattices and HKZ reduction are defined at the start of §3.

\textbf{Theorem 1 (Certifiable time selection for six and seven
runners).} For each N ∈ \{6, 7\} and every u ∈ (ℤ∖\{0\})\^{}\{N−1\}, the
algorithm described below terminates in the exact-arithmetic model and
returns integers a, D with 0 \textless{} a \textless{} D and Δ\_u(a/D) ≥
1/N. The output may be checked using the original input and integer
arithmetic as in Section 5.

\textbf{Scope of the guarantee.} The algorithms use exact integers and
rationals and assume sufficient working storage. A finite Euclidean
descent may require more calls than a particular interpreter permits.
Section 6 gives a reproducible exception in the original six-runner
software and an iterative implementation of the same descent. The
guarantee concerns separation from the specified reference runner. It
does not require simultaneous separation of every pair or maximization
of the minimum separation.

\textbf{Proof outline.} For N = 6, the A49-T01 selector covers five
nonzero signed integer relative speeds under the A49-C02 decision.
Section 3 supplies the constructive coverage argument. For N = 7, the
C45 reader covers six distinct positive integer relative speeds under
the C46 review. Section 4 supplies its constructive coverage argument.

To pass a general seven-runner input to this reader, take the distinct
absolute values of the input, append the least unused positive integers
until there are six values, and sort them. Every original absolute value
is a member of the resulting list. Since ‖−x‖ = ‖x‖, a time safe for
that list is safe for the original input. The seven-runner wrapper in
the pair-sum replay package's replay.py computes the distinct absolute
values, pads the list if needed, and sorts it before calling C45. The
C45 reader itself accepts six distinct positive speeds and removes their
gcd internally.

For either value of N, replacing the returned rational time by its
representative modulo 1 preserves all separations, because the speeds
are integers. That representative lies in (0, 1), since a safe time has
positive separation. Section 5 proves the integer acceptance condition.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{3. Six runners}\label{six-runners}

Throughout this section N = 6. Terms used below: - A lattice L ⊆ ℤ\^{}n
is \textbf{saturated} if L = span\_ℝ(L) ∩ ℤ\^{}n. - The
\textbf{covolume} of a lattice is the square root of the Gram
determinant of any basis. For a rank-two lattice we write D for the Gram
determinant itself. - The \textbf{relation lattice} of a speed vector U
is L = ℤ⁵ ∩ U\^{}⊥. - A basis d\_1, \ldots, d\_k is \textbf{HKZ-reduced}
(Hermite--Korkine--Zolotarev) when d\_1 is a shortest nonzero vector of
the lattice and, for each j, the projection of d\_j orthogonal to d\_1,
\ldots, d\_\{j−1\} is a shortest nonzero vector of the correspondingly
projected lattice. - d\_j* denotes the j-th Gram--Schmidt vector, and
x\_j = ‖d\_j*‖².

\subsubsection{3.1 Normalisation and routing
(A49-T01)}\label{normalisation-and-routing-a49-t01}

\textbf{Lemma 3.1 (normalisation).} Let u = (u\_1, \ldots, u\_5) be
nonzero integers and g = gcd(\textbar u\_1\textbar, \ldots,
\textbar u\_5\textbar). Form the set \{\textbar u\_i\textbar/g\}. Add
the least unused positive integers until it has five elements, and sort
it to obtain U. Then U is a primitive, strictly increasing positive
quintuple. If τ is closed safe for U, then t = τ/g is closed safe for u.

\emph{Proof.} - The retained values have gcd 1, and adding values cannot
increase the gcd. - For each i, \textbar u\_i\textbar/g is an entry of
U, and ‖u\_i t‖ = ‖(\textbar u\_i\textbar/g)τ‖. ∎

\textbf{Routing.} A49-T01 sends U to exactly one route. - If ‖U‖² ≤
21,608, it reads the finite table (§3.1.1). - Otherwise it computes an
HKZ-reduced basis of L, takes its first vector z (a shortest relation)
and Z = ‖z‖², and evaluates the guards of the table below in order.

A relation of squared norm 1 or 2 would force a zero speed or two equal
absolute speeds, so Z ≥ 3.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Guard, in evaluation order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Route
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Soundness
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Coverage record
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Z ≥ 15 & \textbf{rank4}: Babai rounding of the half-integer centre in
the projected lattice & Lemma 3.4(a) & A49-C01, ``High norm'' \\
Z = 14 & \textbf{rank3-Z14}: integral translate of the half-integer
centre into H = z\^{}⊥, then rounding in the projection of H ∩ ℤ⁵ &
Lemma 3.4(b) & A49-C01, ``High norm'' \\
6 ≤ Z ≤ 13 and β\_1 + β\_2 + β\_3 ≤ 4Z/9 − (Z mod 2) &
\textbf{middle-babai} & Lemma 3.4(c) & A49-C01, ``Common entry for the
middle-range certificates'' \\
6 ≤ Z ≤ 13, preceding guard fails & \textbf{plane-middle}: §3.2 on the
plane spanned by U and the lift v of the first reversed-dual vector &
Lemma A45 & A49-C02 items 3--4; Lemma 3.5 \\
Z ≤ 5, x\_1·δ\_1² ≥ 37/36 & \textbf{rank3} & Lemma 3.4(d) & A48-C01 (Z =
3, 4), A47-C11 (Z = 5), indexed by A49-C01 \\
previous test fails, x\_2·δ\_2² ≥ 7/12 & \textbf{rank2} & Lemma 3.4(e) &
same chain; A49-C02 item 4 \\
previous tests fail, a plane centre exists and 4δ\_3²‖U‖² ≥ D &
\textbf{rank1} & Lemma 3.4(f) & same chain \\
all preceding low-Z tests fail & \textbf{plane-low}: §3.2 on the
saturated kernel of the three relations & Lemma A45 & A47-C11,
A48-C01 \\
\end{longtable}

The quantities β\_i, x\_i and δ\_i are defined in Lemma 3.4. All guards
allow equality. The selector returns t = τ/g only after the integer test
of §5 passes on the original input (A49-C02 item 5).

\paragraph{3.1.1 The low-norm table (A47-C11
domain)}\label{the-low-norm-table-a47-c11-domain}

\textbf{Definition (table).} Let V = 146, the largest integer whose
square is at most 21,608. - \emph{Candidates.} For each speed v ≤ V and
0 ≤ k \textless{} v, put x = (6k+1)/(6v). The candidate is x when
2(6k+1) ≤ 6v, and 1 − x otherwise. The distinct candidates, sorted
increasingly as reduced fractions τ\_i = p\_i/q\_i, number 9,789. -
\emph{Masks.} Bit i of the mask of v is 1 exactly when 6·min(r, q\_i −
r) ≥ q\_i, with r = v p\_i mod q\_i. - \emph{Read-out.} The selector
intersects the masks of U\_1, \ldots, U\_5 and returns τ\_i for the
least common bit i.

The table \texttt{finite.json} is produced offline by
\texttt{make\_finite.py}.

\textbf{Lemma 3.2 (endpoint candidates are complete).} Let U be a
quintuple of positive integers, each at most 146. If U has a closed safe
time, then the five masks have a common bit, and the time read out is
closed safe for U.

\emph{Proof.} 1. The read-out time is closed safe because each set bit
certifies the closed test of §5 for that speed. 2. The closed safe set S
= \{t : ‖U\_i t‖ ≥ 1/6 for all i\} is a finite union of closed arcs of
ℝ/ℤ, and it is symmetric under t ↦ −t. 3. S does not contain 0. So if S
is nonempty, it has a boundary point t\_0. At t\_0 some speed v = U\_i
satisfies ‖v t\_0‖ = 1/6, that is, v t\_0 ≡ ±1/6 (mod 1). Hence t\_0 ≡
(6k ± 1)/(6v) for some 0 ≤ k \textless{} v. 4. Since (6k − 1)/(6v) = 1 −
(6(v − k) + 1)/(6v), the point t\_0 or its reflection −t\_0 equals some
(6k′+1)/(6v) modulo 1. 5. The candidate list contains the representative
of that point in {[}0, 1/2{]}. By symmetry this representative lies in
S, so its bit is set in all five masks. ∎

\textbf{Certificate F (the 21,608 domain).} \texttt{finite\_cert.c}
independently checks the table in three steps: - it regenerates the
9,789 candidates and the 146 masks from the definition and checks that
both are bit-for-bit identical to \texttt{finite.json}; - it enumerates
every strictly increasing positive quintuple with ‖U‖² ≤ 21,608; - it
checks that every five-fold mask intersection is nonempty.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Item & Value \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
quintuples ‖U‖² ≤ 21,608 & 83,105,159 \\
primitive among them & 80,545,340 \\
empty intersections & 0 \\
largest index of a first common bit & 8,852 (of 9,789) \\
set mask bits & 956,974 \\
run time & about 1 s (gcc -O2) \\
\end{longtable}

The counts agree with A49-C02 item 2. Every entry of such a U is at most
146, because the four smaller entries contribute at least 1 + 4 + 9 + 16
= 30. Status: finite certificate (computer-checked); Lemma 3.2 is a
proof.

\emph{Origin of 21,608.} The value is the stitching point of the
six-runner coverage chosen in A49-C01; it is a design choice, not a
sharp constant. Every normalised quintuple with ‖U‖² ≤ 21,608 is handled
by the table, and every geometric certificate assumes the closed tail
‖U‖² ≥ 21,609 = 147². The tail enters the middle-branch bounds through Π
β\_i ≤ Z⁴/21,609 (Lemma 3.5b), and the replays for Z = 3, 4 (A48-C01)
and Z = 5 (A47-C11) use it as a closed lower bound. The finite side is
covered twice: by Certificate F and by the A47-C11 finite check, which
enumerates the same 80,545,340 primitive quintuples (5,304 with ‖U‖² ≤
600 and 80,540,036 with 601 ≤ ‖U‖² ≤ 21,608) and finds no miss.

\paragraph{3.1.2 Lattice facts used by the
guards}\label{lattice-facts-used-by-the-guards}

\textbf{Lemma 3.3.} Let Λ be a lattice of rank k with basis d\_1,
\ldots, d\_k and Gram--Schmidt lengths x\_j = ‖d\_j*‖².

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \emph{Reversed dual.} Let d\^{}∨ be the dual basis (d\_i · d\_j\^{}∨ =
  δ\_ij). The reversed dual basis (d\_k\^{}∨, \ldots, d\_1\^{}∨) has
  Gram--Schmidt squared lengths 1/x\_k, \ldots, 1/x\_1.
\item
  \emph{Babai.} Nearest-plane rounding of a target y in a basis with
  Gram--Schmidt vectors b\_j* returns a lattice point w with ‖y − w‖² ≤
  (1/4) Σ\_j ‖b\_j*‖².
\item
  \emph{HKZ chain.} If the basis is HKZ-reduced, then x\_\{j+1\} ≥ (3/4)
  x\_j.
\item
  \emph{Projection duality.} If U ∈ ℤ⁵ is primitive and L = ℤ⁵ ∩ U\^{}⊥,
  the orthogonal projection of ℤ⁵ onto U\^{}⊥ is the dual lattice of L.
  The same holds after first projecting both orthogonally to saturated
  sets of relations, as in A49-C02 item 3.
\end{enumerate}

\emph{Proof.} - (a) and (b) are standard. - (c) Let Λ′ be the lattice
projected orthogonally to d\_1, \ldots, d\_\{j−1\}. Its shortest vector
is d\_j\emph{, of squared length x\_j. Take any w ∈ Λ′ with w ∉ ℝd\_j},
and put m = round(w·d\_j\emph{/x\_j). Then w − m d\_j} ∈ Λ′ is nonzero,
so ‖w − m d\_j\emph{‖² ≥ x\_j. Its component along d\_j} has squared
length at most x\_j/4. Hence the projection of w orthogonal to d\_j* has
squared length at least (3/4)x\_j. The shortest vector of the next
projected lattice, d\_\{j+1\}*, is such a projection. Lemma T11 below is
the case j = 1. - (d) is the standard duality between a saturated
lattice and the projection of ℤ\^{}n onto its orthogonal complement. ∎

\textbf{Lemma T11 (the Z = 14 constant).} Let z be a shortest nonzero
vector of L, with Z = ‖z‖\_2² = 14, and let w ∈ L with w ∉ ℝz. Put j =
round(w·z/Z). Then w − jz ∈ L is nonzero, so ‖w − jz‖\_2² ≥ Z by
minimality. Write π\_z for the orthogonal projection onto z\^{}⊥. Since
\textbar(w − jz)·z\textbar/Z ≤ 1/2, the component of w − jz along z has
squared length at most Z/4. Hence ‖π\_z w‖\_2² = ‖π\_z(w − jz)‖\_2² ≥ Z
− Z/4 = 3Z/4. At Z = 14 this gives 21/2 \textgreater{} 37/4, which is
the bound used by the rank3-Z14 route.

\paragraph{3.1.3 Soundness of the rounding
routes}\label{soundness-of-the-rounding-routes}

In every rounding route the selector chooses a centre c with ‖c\_i −
1/2‖ small or with known phases, a lattice Γ (the projection of the
integer points of the current affine slice, which by Lemma 3.3(d) is
dual to the projected relation lattice) and the reversed dual basis of
an HKZ- or LLL-reduced relation basis. It then rounds and reads t =
(residual · U)/‖U‖² mod 1.

The phase vector of t differs from c, modulo ℤ⁵, by the rounding error
plus any component of c along the relations. The \textbf{margin} of c is
δ = min\_i ‖c\_i‖ − 1/6. If the total Euclidean error is at most δ, then
every phase stays within distance δ of c\_i, and t is closed safe.

\textbf{Lemma 3.4 (route guards).} In each route below the stated guard
implies a total squared error at most δ², so the returned time is closed
safe.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  \emph{rank4 (Z ≥ 15).}
\end{enumerate}

\begin{itemize}
\tightlist
\item
  Centre and margin: c = (1/2, \ldots, 1/2), δ = 1/3.
\item
  Lattice and error: HKZ basis of L (rank 4) with x\_1 = Z, and by Lemma
  3.3(c) x\_j ≥ (3/4)\^{}\{j−1\} Z. With Lemma 3.3(a, b), the error² is
  at most (1/4) Σ\_j 1/x\_j ≤ (1/(4Z))(1 + 4/3 + 16/9 + 64/27) =
  175/(108Z).
\item
  Guard: Z ≥ 15 gives 175/(108Z) \textless{} 1/9 = δ².
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  \emph{rank3-Z14.}
\end{enumerate}

\begin{itemize}
\tightlist
\item
  Centre and margin: Σ z\_i ≡ Σ z\_i² = 14 is even, so z·c is an
  integer. Subtracting an integer point of the hyperplane z·x = z·c
  moves c into z\^{}⊥ without changing its phases, and δ = 1/3.
\item
  Lattice and error: HKZ basis of π\_z(L) (rank 3). Lemma T11 gives x\_1
  ≥ 21/2. The rank-3 chain gives error² ≤ (1/(4x\_1))(1 + 4/3 + 16/9) =
  37/(36x\_1).
\item
  Guard: the program asserts 4x\_1 ≥ 37, so error² ≤ 1/9.
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  \emph{middle-babai (6 ≤ Z ≤ 13).}
\end{enumerate}

\begin{itemize}
\tightlist
\item
  Centre: c = (1/2, \ldots, 1/2) minus an integer vector with z·c =
  z·(1/2, \ldots, 1/2) − round(z·(1/2, \ldots, 1/2)).
\item
  \textbf{Parity term:} Σ z\_i ≡ Z (mod 2). For even Z, c ∈ z\^{}⊥. For
  odd Z, z·c = ±1/2, so c keeps a component along z of squared length
  1/(4Z).
\item
  Lattice: an LLL basis (δ\_LLL = 3/4) of π\_z(L) and its reversed dual.
  Put **β\_i = Z·‖γ\_i*‖²**, where γ\_i* are the Gram--Schmidt vectors
  of the reversed dual basis.
\item
  Error: the error² is the normal part plus the Babai part: (Z mod
  2)/(4Z) + (1/(4Z)) Σ β\_i. The guard Σ β\_i ≤ 4Z/9 − (Z mod 2) is
  exactly the condition that this is at most 1/9.
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{3}
\tightlist
\item
  \emph{rank3 (Z ≤ 5).}
\end{enumerate}

\begin{itemize}
\tightlist
\item
  Centre in z\^{}⊥ (\texttt{first\_center}):

  \begin{itemize}
  \tightlist
  \item
    Z = 4: the half-integer centre, translated, with δ\_1 = 1/3;
  \item
    Z = 5 with all \textbar z\_i\textbar{} ≤ 1: phases ±2/5, with δ\_1 =
    2/5 − 1/6 = 7/30;
  \item
    otherwise: phases ±1/3, with one coordinate ∓2/3, so δ\_1 = 1/6.
  \end{itemize}
\item
  Lattice: HKZ basis of π\_z(L) (rank 3), with x\_1 its first squared
  length.
\item
  Error² ≤ 37/(36x\_1) as in (b). The guard x\_1δ\_1² ≥ 37/36 gives
  error² ≤ δ\_1².
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{4}
\tightlist
\item
  \emph{rank2.}
\end{enumerate}

\begin{itemize}
\tightlist
\item
  Second relation: z\_2 is the first HKZ lift, reduced against z, with
  ‖z\_2‖² ≤ 37 for Z = 3, ≤ 10 for Z = 4, and for Z = 5 ≤ 19 when all
  \textbar z\_i\textbar{} ≤ 1 and ≤ 37 otherwise (A48-C01 for Z = 3, 4;
  A47-C11 for Z = 5; asserted in \texttt{selector.py}).
\item
  Centre: a strict centre on the rank-three kernel of (z, z\_2), read
  exactly from lattice-coordinate grids with denominators 2, \ldots, 12,
  tried in the order 2, 6, 4, 12, 11, 10, 9, 8, 7, 5, 3, with margin
  δ\_2.
\item
  Error: rank-2 HKZ gives error² ≤ (1/(4x\_2))(1 + 4/3) = 7/(12x\_2).
  The guard x\_2δ\_2² ≥ 7/12 suffices.
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{5}
\tightlist
\item
  \emph{rank1.}
\end{enumerate}

\begin{itemize}
\tightlist
\item
  Three relations leave a saturated plane with reduced basis (p, q) and
  Gram determinant D. The centre is read from plane grids with
  denominators 2, \ldots, 12 in the same order, and 13, \ldots, 24 if
  none is found; if there is still none, or the guard below fails, the
  route is plane-low.
\item
  The projection of the plane lattice orthogonal to U inside the plane
  is a one-dimensional lattice of spacing √D/‖U‖ (U is primitive in the
  plane), so rounding moves the centre by at most √D/(2‖U‖).
\item
  The guard 4δ\_3²‖U‖² ≥ D gives error ≤ δ\_3. ∎
\end{itemize}

Status: Lemmas 3.1--3.4 are proofs submitted for review. The
second-relation bounds in (e) and the existence of the grid centres in
(e)--(f) are finite certificates cited from the replay packages A48-C01
(Z = 3, 4) and A47-C11 (Z = 5), SHA-256 in §6. Both list a centre with
positive margin for every non-degenerate rank-two space and report no
plane without a centre (\texttt{no\_centre\ 0}) and no failed witness
(\texttt{witness\_fail\ 0}) on the tail ‖U‖² ≥ 21,609; they are cited,
not rerun for this version. The program raises \texttt{ArithmeticError}
if a cited rank-two centre is missing; no replay or certificate run has
reached that line.

\textbf{Lemma 3.5 (plane-middle determinant).} In the plane-middle
route, let x\_1, x\_2, x\_3 be the Gram--Schmidt squared lengths of the
LLL basis of π\_z(L). Then D = Z·x\_1·x\_2.

\emph{Proof.} 1. The first reversed-dual vector γ\_1 is the dual vector
of d\_3, so ‖γ\_1‖² = 1/x\_3. 2. Its lift v ∈ H ∩ ℤ⁵ satisfies
π\_\{U\^{}⊥\}(v) = γ\_1, because v and U are both orthogonal to z. Hence
D = ‖U‖²‖γ\_1‖² = ‖U‖²/x\_3. 3. Since z is primitive in L and L has
covolume ‖U‖ (U primitive), x\_1 x\_2 x\_3 = ‖U‖²/Z. 4. Steps 2 and 3
give D = Z x\_1 x\_2. ∎

\emph{Why D\_max depends on Z, and is not monotone.} When the guard of
Lemma 3.4(c) fails, the reversed-dual lengths satisfy 1/x\_1 + 1/x\_2 +
1/x\_3 \textgreater{} 4/9 − (Z mod 2)/Z. - For odd Z the right side is
smaller, so the guard fails over a larger region of (x\_1, x\_2, x\_3),
and larger products x\_1x\_2 remain possible. - Together with the LLL
conditions and x\_1 ≥ 3Z/4 (Lemma 3.3(c)), this is why the bounds
alternate: D\_max(Z) = 647, 4630, 246, 728, 289, 521, 332, 540 for Z =
6, \ldots, 13. The odd values 7, 9, 11 and 13 carry the larger bounds
4630, 728, 521 and 540, compared with 246, 289 and 332 for Z = 8, 10 and
12. - Z = 6 is the exception among the even values: there the lower
bound x\_1 ≥ 3Z/4 is smallest, so 1/x\_1 can be largest. - The exact
values come from Lemma 3.5b. Without the tail condition ‖U‖² ≥ 21,609
(used in step 3 of its proof), the parity term, the LLL ratios and x\_1
≥ 3Z/4 give only weaker bounds (for example about 991 at Z = 8).

\textbf{Lemma 3.5b (the eight bounds D\_max, A49-C01).} Let 6 ≤ Z ≤ 13
and ‖U‖² ≥ 21,609, and suppose the middle-babai guard fails. Put β\_1 =
Z/x\_3, β\_2 = Z/x\_2, β\_3 = Z/x\_1 (these are the β\_i of Lemma
3.4(c), since the reversed dual has Gram--Schmidt squared lengths
1/x\_3, 1/x\_2, 1/x\_1), and S = 4Z/9 − (Z mod 2). Then D \textless{}
Z³/m(Z), with m(Z) from the table below, so D ≤ D\_max(Z).

\emph{Proof.} 1. \emph{Constraints.} LLL with δ = 3/4 gives x\_\{j+1\} ≥
x\_j/2, that is β\_1 ≤ 2β\_2 and β\_2 ≤ 2β\_3. Lemma 3.3(c) gives x\_1 ≥
3Z/4, so β\_3 ≤ 4/3; the weaker β\_3 ≤ 2 suffices. The failed guard
gives β\_1 + β\_2 + β\_3 \textgreater{} S. Lemma 3.5, step 3, gives
β\_1β\_2β\_3 = Z³/(x\_1x\_2x\_3) = Z⁴/‖U‖² ≤ Z⁴/21,609. Lemma 3.5 gives
D = Z x\_1 x\_2 = Z³/(β\_2β\_3). 2. \emph{Vertices.} A product of
coordinates is quasiconcave on the closed nonnegative orthant (its
superlevel sets are convex), so its minimum over a bounded polytope in
that orthant is attained at a vertex. The polytopes below are bounded,
since β\_3 ≤ 2, β\_2 ≤ 2β\_3 and β\_1 ≤ 2β\_2. 3. \emph{β\_1 \textless{}
1/2.} On the closed polytope \{β\_1 ≤ 2β\_2, β\_2 ≤ 2β\_3, β\_3 ≤ 2,
β\_1 + β\_2 + β\_3 ≥ S, β\_1 ≥ 1/2\} every vertex has β\_1β\_2β\_3
\textgreater{} Z⁴/21,609. By step 2 the whole polytope does, which
contradicts step 1. Hence β\_1 \textless{} 1/2. 4. \emph{Two planar
bounds.} From β\_1 ≤ 2β\_2, 3β\_2 + β\_3 ≥ β\_1 + β\_2 + β\_3
\textgreater{} S. From β\_1 \textless{} 1/2, β\_2 + β\_3 \textgreater{}
S − 1/2. For each of the two inequalities w β\_2 + β\_3 \textgreater{}
T, minimise β\_2β\_3 over the closed polygon \{β\_2 ≤ 2β\_3, β\_3 ≤ 2,
β\_2, β\_3 ≥ 0, w β\_2 + β\_3 ≥ T\} at its vertices, and let m(Z) be the
larger of the two minima. 5. \emph{Strictness.} Let w β\_2 + β\_3
\textgreater{} T be the inequality of step 4 whose polygon gives m(Z),
and note m(Z) \textgreater{} 0 for every Z (table). Suppose some (β\_2,
β\_3) satisfies this strict inequality together with β\_2 ≤ 2β\_3, β\_3
≤ 2 and β\_2, β\_3 ≥ 0, and has β\_2β\_3 = m(Z). Then β\_2
\textgreater{} 0 and β\_3 \textgreater{} 0. Replace β\_2 by β\_2 − ε
with 0 \textless{} ε \textless{} β\_2. This keeps β\_2 ≤ 2β\_3, β\_3 ≤ 2
and β\_2 ≥ 0, and for ε small enough it keeps the strict inequality,
since that inequality has slack. The new point lies in the closed
polygon and has product (β\_2 − ε)β\_3 \textless{} m(Z), contradicting
the minimality of m(Z). Hence β\_2β\_3 \textgreater{} m(Z) at every such
point, and D = Z³/(β\_2β\_3) \textless{} Z³/m(Z). ∎

\begin{longtable}[]{@{}lllll@{}}
\toprule\noalign{}
Z & S & m(Z) & Z³/m(Z) & D\_max(Z) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
6 & 8/3 & 1/3 & 648 & 647 \\
7 & 19/9 & 2/27 & 9261/2 & 4,630 \\
8 & 32/9 & 3025/1458 & 746496/3025 ≈ 246.78 & 246 \\
9 & 3 & 1 & 729 & 728 \\
10 & 40/9 & 5041/1458 & 1458000/5041 ≈ 289.23 & 289 \\
11 & 35/9 & 3721/1458 & 1940598/3721 ≈ 521.53 & 521 \\
12 & 16/3 & 841/162 & 279936/841 ≈ 332.86 & 332 \\
13 & 43/9 & 5929/1458 & 3203226/5929 ≈ 540.26 & 540 \\
\end{longtable}

The vertex enumeration and the exclusion β\_1 ≥ 1/2 (true for every Z)
are computed in exact rational arithmetic by \texttt{bridge\_bounds.py}
(A49-C01); a rerun reproduces its log byte for byte. These are the
values of \texttt{MIDDLE\_BOUNDS} in \texttt{selector.py}. For Z = 6 the
certificate A46 covers D ≤ 744, beyond the bound 647.

Status: Lemma 3.5 and Lemma 3.5b are proofs submitted for review; the
vertex computation is TEST (\texttt{bridge\_bounds.py}).

\emph{Test.} On structured planes U = ap + bq (6,000 tries), every
plane-middle case satisfied D = Z x\_1 x\_2 and D ≤ D\_max(Z), and every
output passed §5 (\texttt{middle\_test2.py}).

\textbf{Theorem 3.6 (six-runner coverage).} For every u ∈ (ℤ∖\{0\})⁵,
the A49-T01 algorithm in the model of Theorem 1 terminates and returns a
closed safe time.

\emph{Proof.} 1. Lemma 3.1 reduces u to U. 2. If ‖U‖² ≤ 21,608,
Certificate F and Lemma 3.2 give a closed safe time. 3. Otherwise the
guards are evaluated in a fixed order, and each rounding route that
fires is sound by Lemma 3.4. 4. A route that does not fire passes to the
next. Both chains end in a plane route, which returns a time if and only
if a closed safe time exists (Lemma A45). 5. A closed safe time exists
by the six-runner theorem (BHK01). Independently, for every plane
reachable from the selector, the A49-C01 correspondence table supplies a
finite plane certificate (§3.2). 6. Lemmas 3.4(e) and 3.5 supply the
cited bounds for the route guards. Lattice reduction and fixed-rank
enumeration are described in §3.3. In the plane rule (§3.2), each
Euclidean division with a nonzero divisor strictly decreases the
absolute remainder relative to that divisor. The Bézout coefficients can
be maintained iteratively. The polygon loop has finitely many labels.
These arguments establish algorithmic termination. The implementation
note in §6 addresses call depth. ∎

\subsubsection{\texorpdfstring{3.2 Exact phase polygon on a saturated
plane (A45,
\texttt{poly45.py})}{3.2 Exact phase polygon on a saturated plane (A45, poly45.py)}}\label{exact-phase-polygon-on-a-saturated-plane-a45-poly45.py}

Two branches of A49-T01 end on a two-dimensional lattice, called a
\emph{plane}: - \texttt{plane-middle}: the shortest relation has squared
norm Z ∈ \{6, \ldots, 13\} and direct rounding fails; -
\texttt{plane-low}: Z ≤ 5 and the rank-three, rank-two and rank-one
readings all fail.

In both branches the selector has an integer basis (p, q) of a saturated
plane lattice containing the primitive input. So

U = a·p + b·q, with a, b ∈ ℤ and gcd(a, b) = 1.

For the \texttt{plane-middle} branch, A49-C02 item 3 proves that the
program's basis spans the full integer lattice of the plane.

\textbf{Phase coordinates.} Put (x, y) = (ta, tb) mod ℤ². Then t·U\_i ≡
p\_i x + q\_i y (mod 1) for every i. The closed safe set in the unit
square is a finite union of closed convex polygons

P\_k = {[}0, 1{]}² ∩ ⋂\_i \{ k\_i + 1/6 ≤ p\_i x + q\_i y ≤ k\_i + 5/6
\},

one for each integer label vector k. Each k\_i ranges over the integers
between ⌈min l\_i − 5/6⌉ and ⌊max l\_i − 1/6⌋, where min and max of l\_i
= p\_i x + q\_i y are taken over the corners of the square. The
half-planes are closed, so equality N b\_i = D is kept; degenerate
polygons (segments or single points) are kept as well.

\textbf{The orbit.} As t runs over ℝ, the point (ta, tb) mod ℤ² runs
over the closed geodesic

\{ (x, y) : b x − a y ∈ ℤ \},

a family of parallel lines.

\textbf{Rule A45.} For each polygon P\_k in turn: 1. Evaluate h = b x −
a y at the vertices. Let m be the minimum and M the maximum. 2. If ⌈m⌉ ≤
M, put j = ⌈m⌉. If m \textless{} M, let X be the point with h = j on the
segment between vertices attaining the two extrema. If m = M (then j = m
is an integer), let X be any vertex of P\_k. 3. Return t = (α X\_x + β
X\_y) mod 1, where α, β ∈ ℤ satisfy α a + β b = 1.

\textbf{Lemma A45.} The rule returns a time if and only if the input has
a closed safe time. Every time it returns is closed safe.

\emph{Proof.} - \textbf{Returned times are safe.} P\_k is convex and h
is linear, so X ∈ P\_k. Since b X\_x − a X\_y = j ∈ ℤ and gcd(a, b) = 1,
there is w ∈ ℤ² with X − w = τ(a, b) for a real τ. Then α X\_x + β X\_y
= τ + (α w\_x + β w\_y), so t ≡ τ (mod 1). Hence (ta, tb) ≡ X (mod ℤ²),
and t·U\_i ≡ p\_i X\_x + q\_i X\_y ∈ {[}k\_i + 1/6, k\_i + 5/6{]}. So
every ‖t U\_i‖ ≥ 1/6. - \textbf{Safe times are found.} If some t is
closed safe, then (ta, tb) mod ℤ² lies in some P\_k and on a line h = j.
On the convex polygon P\_k the linear function h takes exactly the
values {[}m, M{]}, so the rule finds an integer j in that interval for
the first such polygon in its order. ∎

\textbf{Reading cost and polygon count.} The rule makes one pass through
the polygons of the plane. For each coordinate i, the linear function
l\_i(x, y) = p\_i x + q\_i y on {[}0,1{]}² attains its minimum min(0,
p\_i) + min(0, q\_i) and its maximum max(0, p\_i) + max(0, q\_i) at
corners of the square. Both are integers and they differ by
\textbar p\_i\textbar{} + \textbar q\_i\textbar{} ≥ 1 (since U\_i = a
p\_i + b q\_i \textgreater{} 0). Because the ends are integers, ⌈min
l\_i − 5/6⌉ = min l\_i and ⌊max l\_i − 1/6⌋ = max l\_i − 1, so k\_i
takes exactly \textbar p\_i\textbar{} + \textbar q\_i\textbar{} values,
and the rule examines at most Π\_i (\textbar p\_i\textbar{} +
\textbar q\_i\textbar) label vectors k (1 · 6 · 5 · 7 · 8 = 1,680 in the
worked example below). The nonempty polygons P\_k are cells of the
arrangement of the 2 Σ\_i (\textbar p\_i\textbar{} +
\textbar q\_i\textbar) strip-boundary lines, so their number depends
only on the plane basis (p, q), not on ‖U‖. For the LLL-reduced plane
basis (δ\_LLL = 3/4) we have ‖p‖² ≤ √(2D) and ‖q‖² ≤ D + √(2D)/4, so
this count is bounded in terms of D alone. The plane is bounded by the
branch certificates: the Gram determinant D =
\textbar p\textbar²\textbar q\textbar² − (p·q)² satisfies D ≤ 647, 4630,
246, 728, 289, 521, 332, 540 for Z = 6, \ldots, 13 (A49-C02 item 4), and
the low planes come from the bounded projection families of A47/A48. All
arithmetic is exact rational arithmetic, and its bit cost is polynomial
in log ‖U‖ (through a, b and the Bézout integers α, β).

Status: the label count is a proof submitted for review; the
worked-example counts are TEST (\texttt{verify\_neon\_v10.py}).

\textbf{Worked example.} For u = (14, −67, −87, 112, −70), the input
normalises to U = (14, 67, 70, 87, 112). - The shortest relation is z =
(−1, 1, −2, 1, 0), so Z = 7, and the branch is \texttt{plane-middle}. -
The plane basis is p = (0, −1, 0, 1, 0), q = (−1, −5, −5, −6, −8), with
D = 301 and U = 3p − 14q. - The first polygon hit has label k = (−1, −5,
−5, −5, −7) and is a segment. The rule reads X = (17/28, 5/6), on the
line h = −11. - It returns t = 73/84. Folded numerators modulo 84 for
the sorted vector U: (14, 19, 14, 33, 28). The minimum is 14, and 6·14 =
84, so the certificate passes at equality.

This equality describes the selected time. On the same sorted input, t =
1/9 has folded numerators (4, 4, 2, 3, 4), so Δ\_U(1/9) = 2/9
\textgreater{} 1/6. The first acceptable polygon need not give a global
maximizer.

\textbf{Plane certificates.} The orbit criterion above makes the
phase-polygon rule a complete readout on the given plane. Coverage of
the planes reached by the selector comes from the A49-C01 correspondence
table and the low-relation certificates cited there. For the middle
branch the eight pairs (Z,D\_max) are
(6,647),(7,4630),(8,246),(9,728),(10,289),(11,521),(12,332),(13,540).
The table assigns A46 to Z=6, A45 and A45-T01 to Z=7 on D ≤ 728 and 729
≤ D ≤ 4630, respectively, and A44, A43, A42, A41, A40, A38 to
Z=8,\ldots,13, respectively. The Z=6 bound lies in A46's certified range
1 ≤ D ≤ 744. The selector constructs the closed polygons from the
saturated plane basis at run time.

\textbf{Reproduction evidence.} The A45/A46 exact replay supplement
(SHA-256
0cebd90e830ed318806bbab0d96973f3a587e68b82e7d54cb2afdb7804d27b03)
records agreement on 16,901,376 upper-range A45 plane keys and 84,956
exception positions and centres. The exact residual replay checked
56,504 points. The A46 replay reports zero failures. These are the
replay results for the cited finite certificates.

\subsubsection{3.3 How an input reaches a
witness}\label{how-an-input-reaches-a-witness}

In short: 1. Normalise to a primitive increasing quintuple U (Lemma
3.1). 2. If ‖U‖² ≤ 21,608, read the low-norm table (§3.1.1). 3.
Otherwise follow the route table of §3.1, which ends either in a lattice
rounding (Lemma 3.4) or in the plane read-out of §3.2. 4. Finally divide
by g and apply the integer check of §5 to the original speeds.

The coverage statement is Theorem 3.6.

\textbf{HKZ and exact shortest vectors.} The HKZ reduction in
\texttt{lattice.py} first applies LLL (δ\_LLL = 3/4). It then finds a
shortest vector by exact rational enumeration with Gram--Schmidt bounds
(\texttt{shortest\_coeff}), starting from the length of the first LLL
vector. It completes the basis unimodularly and recurses on the
projected lattice of rank at most three. Ties keep the first vector
found in the enumeration order, so the result is deterministic.
\texttt{replay.py} cross-checks 100 HKZ computations exactly.

\textbf{Replay (TEST).} On our run, \texttt{replay.py} reproduced
\texttt{replay.log} line for line. The run covered all nine routes, the
norm boundary 21,608/21,609/21,610, separation exactly 1/6, Z = 14,
signed and scaled inputs, repeats, the complete finite-mask bits, and
the 100 exact HKZ cross-checks. Certificate F (§3.1.1) checks the whole
low-norm domain.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{4. Seven runners}\label{seven-runners}

\subsubsection{4.1 Overview of the reader}\label{overview-of-the-reader}

The input is six distinct positive integers (after the reduction in §2),
divided by their greatest common divisor d.~A time t found for the
primitive speeds becomes t/d for the original speeds.

The reader \texttt{reader/t7.py} (C45) tries the following routes in
order. Each route either returns a time or passes the input on.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Equal spacing.} If the primitive input is (1, 2, 3, 4, 5, 6),
  return t = 1/(7d). For the primitive vector, the safe times modulo 1
  are j/7 for j = 1, \ldots, 6, all at equality (Proposition 4.5, §4.8).
\item
  \textbf{Fixed-denominator anchors (§4.5).} If the input lies in one of
  the certified residual families, take the lowest admissible numerator
  a on its certified denominator q and return a/(dq).
\item
  \textbf{Recursive safe centre and full phase-layer reading
  (§§4.2--4.4).} Otherwise, find a rational safe centre on a sublattice
  of low rank, round to the projected lattice, and, if rounding fails,
  search the rank-three phase layers up to reflection, stopping at the
  first strict witness.
\end{enumerate}

\textbf{Why the routes cover everything.} - Route 3 is complete for
strict safety (§4.3): it returns a strictly safe time whenever one
exists. - The inputs with no strictly safe time (``zero-measure''
inputs) are confined by Theorem 4.3 (C41--C44, §4.6) to the families
that route 2 certifies, or to equal spacing. - Corollary 4.4 (§4.6, from
the C45 record) closes this classification: among strictly increasing
primitive positive six-tuples, only (1, 2, 3, 4, 5, 6) has no strictly
safe time.

\subsubsection{4.2 Recursive safe centres and finite-core reduction
(Q38)}\label{recursive-safe-centres-and-finite-core-reduction-q38}

The Q38 centre-and-rounding procedure gives a bound on the squared norm
of inputs that reach the end of its five stages. The C45 reader uses the
centres and rounding at ranks zero through three.

\textbf{Theorem 4.1 (Recursive safe centre and covolume chain, Q38).}
*Let v ∈ ℤ\_\{\textgreater0\}\^{}6 be primitive with distinct entries.
If ‖v‖\_2² \textgreater{} 2,038,268,925 (in particular, whenever max\_i
v\_i \textgreater{} 45,147), the five-round recursive
centre-and-rounding procedure terminates at some rank r ∈ \{0,1,2,3,4\}
with a strictly safe rational time t = a/D satisfying 7 b\_i
\textgreater{} D for all i = 1,\ldots,6.*

\textbf{Proof.} We maintain an increasing chain of saturated integer
relation lattices L\_r ⊆ ℤ⁶ ∩ v\^{}⊥ of rank r (0 ≤ r ≤ 5), represented
by a full-row-rank integer basis matrix A ∈ ℤ\^{}(r × 6) with A v = 0
and squared covolume D\_r = det(A Aᵀ) (D\_0 = 1).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Construction of a safe centre x\_0 ∈ ker A.}

  \begin{itemize}
  \tightlist
  \item
    For r = 0, take the box centre x\_0 = (1/2,\ldots,1/2), which has
    safety margin δ\_0 = 1/2 - 1/7 = 5/14. For example, for v = (1, 3,
    5, 7, 9, 11) C45 returns at rank 0 the time t = 1/2, with minimum
    gap 1/2.
  \item
    For r = 1, let A = {[}aᵀ{]} with s = ‖a‖\_1. If s is even, the
    half-integer centre c = (1/2,\ldots,1/2) has a·c = (1/2)Σ\_i a\_i ∈
    ℤ. Since a is primitive there is an integer vector b with a·b = 1,
    and x\_0 = c − (a·c)b satisfies a·x\_0 = 0, so x\_0 ∈ ker A. Because
    (a·c)b is an integer vector, x\_0 has the same phases as c, so its
    margin is δ\_1 = 5/14. If s is odd, put c′ = c − (1/(2s))·sgn(a).
    Then a·c′ = (1/2)(Σ\_i a\_i − 1) ∈ ℤ, because Σ\_i a\_i ≡ s (mod 2).
    With the same integer vector b, put x\_0 = c′ − (a·c′)b. Then a·x\_0
    = 0, so x\_0 ∈ ker A, and since (a·c′)b is an integer vector, x\_0
    has the phases of c′. Its margin is at least 5/14 - 1/(2s) (distinct
    positive speeds exclude s = 1; for s = 3 the margin is 4/21 with
    D\_1 ≤ 5; for odd s ≥ 5 the margin is at least 9/35).
  \item
    For r ∈ \{2,3,4\}, consider the polytope 𝒫 = \{y ∈ ℝ⁶ : A y = 0,
    y\_i ≥ 1\}. Scaling v shows 𝒫 ≠ ∅, and minimizing Σ\_i y\_i over 𝒫
    has bounded sublevel sets, hence attains a rational optimal vertex
    y\emph{. At least n - r coordinates of y} equal 1: if more than r
    coordinates were strictly greater than 1, a nonzero kernel vector
    supported on those free coordinates would allow positive and
    negative perturbations contradicting vertex optimality. Scaling y*
    to a primitive integer vector w ∈ ℤ\_\{\textgreater0\}\^{}6 ∩ ker A
    yields at most r + 1 distinct speed values. Deduplicating w and
    invoking a selector for at most r + 2 runners (fewer than N = 7)
    produces a rational time t\_0 with ‖ w\_i t\_0 ‖ ≥ 1/(r+2), so x\_0
    = t\_0 w ∈ ker A is a safe centre. (The frozen implementation
    (\texttt{small\_runner\_time} in \texttt{reader/selector7.py}) uses
    the bundled Q37 reader for five distinct speeds. For the existence
    argument, the six-runner selector in §3 also suffices. For fewer
    values, \texttt{small\_runner\_time} checks the rational endpoints
    (Mk + e)/(Mv) for each speed v, each 0 ≤ k \textless{} v and e ∈
    \{1, M − 1\}, where M is the number of runners, and returns the
    first that passes the closed test. This check is complete: if the
    closed safe set for M runners is nonempty, it is a finite union of
    closed intervals modulo 1, and an endpoint of any of them satisfies
    v t = k ± 1/M for some speed v, which is one of the enumerated
    points. Nonemptiness for M ≤ 5 runners is a classical case of the
    conjecture (see the surveys Bar12 and PS24 in §7).) The margin of
    x\_0 is
  \end{itemize}
\end{enumerate}

δ\_r = 1/(r+2) - 1/7 \textgreater{} 0,

\begin{verbatim}
 giving δ_2 = 3/28, δ_3 = 2/35, and δ_4 = 1/42. Expanding the Cramer's rule numerators of y* along the n - r fixed columns bounds every auxiliary speed by max_i w_i ≤ (6 - r)√D_r (at most 77, 521, 4,299 at ranks 2, 3, 4, respectively; Lemma 4.1a).
\end{verbatim}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{1}
\tightlist
\item
  \emph{Witness construction and rank increment on failure.} Project the
  orthogonal lattice L\_r\^{}⊥ ∩ ℤ⁶ onto v\^{}⊥ to obtain a lattice Γ\_r
  of rank m = 5 - r, and apply exact rational LLL reduction with Lovász
  parameter 1 (with Gauss reduction on the first two basis vectors). Let
  h = ‖b\_m*‖\_2 be the last Gram--Schmidt norm. Rounding x\_0 in Γ\_r
  (nearest integer for m = 1; applying nearest-integer rounding until
  two coordinates remain and testing all four corners for m ≥ 2) yields
  an integer vector z ∈ L\_r\^{}⊥ ∩ ℤ⁶ satisfying
\end{enumerate}

‖π\_v(x\_0 − z)‖\emph{2² ≤ c\_m h², with c\_1 = 1/4, c\_2 = 1/2 (Lemma
4.1c), c\_m = (4/3)·c}(m−1) + 1/4 (m ≥ 3).

Put

t* = ((x\_0 - z) · v)/‖v‖\_2²,

so that x\_0 − z − t* v = π\_v(x\_0 − z) holds exactly. The candidate
rational time is t = t* mod 1. Since v is an integer vector, replacing
t* by t changes each v\_i t* by an integer and leaves every phase
unchanged. Hence every phase satisfies ‖ v\_i t ‖ ≥ 1/7 + δ\_r -
‖π\_v(x\_0 - z)‖\_2. Consequently, c\_m h² \textless{} δ\_r² suffices
for strict safety. The procedure accepts any strictly safe candidate,
rescaling by 1/d for the original input. A failed strict test therefore
implies c\_m h² ≥ δ\_r². The dual functional b\_m* / h² takes value 1 on
the last basis vector and 0 on all earlier basis vectors; extending it
via the integer-lift basis yields a new primitive integer relation
orthogonal to v at orthogonal distance 1/h from span(L\_r), maintaining
saturation (Lemma 4.1b) and giving

D\_(r+1) = D\_r/h² ≤ ⌊ D\_r c\_m/δ\_r² ⌋.

Iterating from D\_0 = 1 yields the covolume chain: - r = 0 (m = 5, c\_5
= 239/108, δ\_0 = 5/14): D\_1 ≤ 17; - r = 1 (m = 4, c\_4 = 53/36, three
parity branches, using D\_1 = Σ\_i a\_i² ≡ Σ\_i a\_i ≡ s (mod 2): even s
⇒ D\_1 ≤ 16, since D\_1 ≤ 17 and D\_1 is even; D\_2 ≤ 184; s = 3 ⇒ D\_1
≤ 5, D\_2 ≤ 202; odd s ≥ 5 ⇒ D\_1 ≤ 17, D\_2 ≤ 378): D\_2 ≤ 378; - r = 2
(m = 3, c\_3 = 11/12, δ\_2 = 3/28): D\_3 ≤ 30,184; - r = 3 (m = 2, c\_2
= 1/2, δ\_3 = 2/35): D\_4 ≤ 4,621,925; - r = 4 (m = 1, c\_1 = 1/4, δ\_4
= 1/42): D\_5 ≤ 2,038,268,925.

At full rank r = 5, L\_5 = ℤ⁶ ∩ v\^{}⊥ and primitivity of v implies D\_5
= ‖v‖\_2², completing the proof. ∎

\textbf{Lemma 4.1a (auxiliary vertex and Cramer bound).} Let A ∈
ℤ\^{}\{r×6\} (2 ≤ r ≤ 4) have full row rank, with saturated row lattice
of squared covolume D\_r = det(AAᵀ), and let A v = 0 for a positive v.
1. The polytope 𝒫 = \{y : Ay = 0, y ≥ 1\} is nonempty, and Σy is bounded
below on it, so a vertex y* minimises Σy. 2. At a vertex the active
constraints have rank 6, so at least 6 − r coordinates equal 1. Choose a
set F of 6 − r of them for which the complementary set S, with
\textbar S\textbar{} = r, gives an invertible A\_S. Then A\_S y\_S =
−A\_F 1. 3. By Cramer's rule, \textbar det A\_S\textbar·y* is an integer
vector. Its entries are \textbar det A\_S\textbar{} on F, and on S they
are determinants of A\_S with one column replaced by −A\_F 1. 4.
Expanding along the replaced column, each such determinant is a signed
sum of at most 6 − r maximal minors of A. 5. By Cauchy--Binet, Σ\_T
det(A\_T)² = det(AAᵀ) = D\_r, so each maximal minor is at most √D\_r.
Hence every entry of w = \textbar det A\_S\textbar·y* (and of its
primitive part) is at most (6 − r)√D\_r.

This gives 77, 521 and 4,299 at ranks 2, 3 and 4.

\textbf{Lemma 4.1b (rank increase keeps saturation).} Let L\_r be
saturated and M = ℤ⁶ ∩ ker A, of rank 6 − r and covolume √D\_r. Let
b\_1, \ldots, b\_m (m = 5 − r) be the reduced basis of π\_v(M), with
integer lifts g\_1, \ldots, g\_m, and let h = ‖b\_m\emph{‖. 1. Put M′ =
ℤ⁶ ∩ span(v, g\_1, \ldots, g\_\{m−1\}), and L\_\{r+1\} = ℤ⁶ ∩ (M′)\^{}⊥.
2. L\_\{r+1\} is saturated by construction. It contains L\_r and has
rank r + 1. 3. Since v, g\_1, \ldots, g\_m is a basis of M and the last
vector lies at distance h from span(M′), we have covol(M′) = covol(M)/h.
4. A saturated lattice and the integer lattice of its orthogonal
complement have equal covolume, so D\_\{r+1\} = D\_r/h². 5. Choose z ∈
L\_\{r+1\} with z·g\_m = 1. Such a z exists because M is saturated, so
its basis (v, g\_1, \ldots, g\_m) extends to an integer basis of ℤ⁶.
Take the dual row for g\_m. This row annihilates M′ and in particular v.
For every w ∈ L\_\{r+1\}, the vector w − (w·g\_m)z annihilates all of M
and hence belongs to L\_r by saturation of L\_r. Thus L\_\{r+1\} = L\_r
⊕ ℤz. The projection of z onto span(M) is b\_m}/h², so its distance from
span(L\_r) is 1/h. Subtracting integer combinations of the old rows
preserves z·g\_m = 1. This is the normalization used in
\texttt{reader/selector.py}, function \texttt{extend\_relations}.

\textbf{Why the quotient matters.} A primitive vector outside span(L\_r)
gives an independent relation. To extend the lattice basis it must
generate L\_\{r+1\}/L\_r, equivalently its pairing with g\_m must have
absolute value one. On v = (1, 2, 3, 4, 6, 7), the first two rows from
the frozen reader are a = (1, 0, 0, 0, 1, −1) and b = (0, 0, −1, −1, 0,
1). At the second extension g\_m = (0, 0, 0, 0, 1, 1), so a·g\_m = 0 and
b·g\_m = 1. The row a + 2b is itself primitive, but replacing b by it
gives a sublattice of index two. The Gram determinant changes from 8 to
32.

\textbf{Lemma 4.1c (Two-dimensional covering radius of a Gauss-reduced
basis).} *Let (b\_1, b\_2) be a Gauss-reduced basis of a planar lattice
Λ ⊂ ℝ², meaning ‖b\_1‖\_2 ≤ ‖b\_2‖\_2 and \textbar⟨ b\_1, b\_2
⟩\textbar{} ≤ (1/2)‖b\_1‖\_2², and let h\_2 = ‖b\_2*‖\_2 be the second
Gram--Schmidt norm. Then every point x ∈ ℝ² lies at Euclidean distance
at most h\_2/√2 from some lattice point of Λ (in particular, among the
four corners of the fundamental parallelogram containing x).
Equivalently, the covering radius R(Λ) satisfies R(Λ) ≤ h\_2/√2, giving
c\_2 = 1/2 in ‖π\_v(x\_0 − z)‖² ≤ c\_2 h².*

\emph{Proof.} Replacing b\_2 by -b\_2 if necessary and choosing
orthonormal coordinates along b\_1 and b\_2*, write b\_1 = (h\_1, 0) and
b\_2 = (μ h\_1, h\_2) with h\_1 = ‖b\_1‖\_2 \textgreater{} 0, h\_2
\textgreater{} 0, and 0 ≤ μ ≤ 1/2. Set t = h\_1/h\_2. The Gauss
condition ‖b\_1‖\_2² ≤ ‖b\_2‖\_2² reads h\_1² ≤ μ² h\_1² + h\_2², i.e.,
(1 - μ²)t² ≤ 1. Because 0 ≤ ⟨ b\_1, b\_2 ⟩ ≤ (1/2)‖b\_1‖\_2² ≤
(1/2)‖b\_2‖\_2², the triangle (0, b\_1, b\_2) is non-obtuse (all three
interior angles are at most π/2), and every point of the fundamental
parallelogram \{s\_1 b\_1 + s\_2 b\_2 : 0 ≤ s\_1, s\_2 ≤ 1\} lies in
either (0, b\_1, b\_2) or its congruent reflection (b\_1 + b\_2, b\_1,
b\_2). Let R be the circumradius of either triangle. If x is a convex
combination of its vertices p\_i with weights λ\_i and o is its
circumcentre, then Σ\_i λ\_i ‖x − p\_i‖² = R² − ‖x − o‖² ≤ R². At least
one corner is within R of x. Consequently R(Λ) ≤ R, which suffices here.
Using R = (‖b\_1‖\_2 ‖b\_2‖\_2 ‖b\_2 - b\_1‖\_2)/(4 · (1/2) h\_1 h\_2) =
(‖b\_2‖\_2 ‖b\_2 - b\_1‖\_2)/(2 h\_2) and (1-μ²)t² ≤ 1, we obtain

(4 R²)/(h\_2²) = (1 + μ² t²)(1 + (1-μ)² t²) ≤ (1 + (μ²)/(1-μ²))(1 +
((1-μ)²)/(1-μ²)) = 1/(1-μ²)·2/(1+μ) = 2/((1-μ)(1+μ)²).

For every μ ∈ {[}0, 1/2{]}, we have (1-μ)(1+μ)² = 1 + μ(1 - μ - μ²) ≥ 1
(since 1 - μ - μ² ≥ 1/4 \textgreater{} 0). Therefore 4 R² / h\_2² ≤ 2,
i.e., R(Λ) ≤ h\_2/√2 (with equality only for the square lattice μ = 0,
h\_1 = h\_2). ∎

Status: Lemmas 4.1a--4.1c are proofs submitted for review; they supply
the steps cited in the proof of Theorem 4.1. The inequality (1 − μ)(1 +
μ)² ≥ 1 on {[}0, 1/2{]} is also checked in \texttt{verify\_neon\_v10.py}
(TEST).

\textbf{Handoff.} Any input that does not return a strictly safe witness
at ranks 0, 1, 2 reaches rank 3 with D\_3 ≤ 30,184 and is handed off to
the Q41 rank-three incircle bound and full-phase-layer reader (§4.3
full-phase-layer reading; §4.4 incircle bound).

\textbf{Role of the rank-four step.} The proof of the finite-core bound
uses the full Q38 chain, including rank four and the Q37 auxiliary
reader (Q37 returns a closed safe time at threshold 1/6 for any five
distinct positive integer relative speeds). For the frozen C45
implementation, a failed rank-three rounding leads to the Q41 centre
layer and then, if needed, to the remaining phase layers.

\subsubsection{4.3 Reading over all phase layers
(Q41)}\label{reading-over-all-phase-layers-q41}

We work in the setting of Q38 at rank three: - a saturated relation
lattice L\_3 with matrix A (so A v = 0), whose i-th row we write a\_iᵀ;
- V = ker A; - a unimodular basis (v, g\_1, g\_2, d\_1, d\_2, d\_3) of
ℤ⁶ with V ∩ ℤ⁶ = ℤv ⊕ ℤg\_1 ⊕ ℤg\_2; - the projection π\_v along v, and
Γ = π\_v(V ∩ ℤ⁶), a planar lattice; - B = (1/7, 6/7)⁶, the open box of
strictly safe phase vectors.

For γ ∈ ℤ³ put K(γ) = Σ\_j γ\_j d\_j. The \emph{layer label} is m = Πγ,
where Π = {[}a\_i·d\_j{]} is unimodular.

\textbf{Theorem E (all-layer equivalence).} \emph{A strictly safe time t
∈ ℝ exists for v if and only if there is a vector γ ∈ ℤ³ with m = Πγ ∈
A(B) for which the open polygon}

P\_m = π\_v(V ∩ (B − K(γ)))

\emph{contains a point of Γ.}

\emph{Proof.} First note that saturation of L\_3 implies Aℤ⁶ = ℤ³; since
A(V ∩ ℤ⁶) = \{0\} and (v, g\_1, g\_2, d\_1, d\_2, d\_3) spans ℤ⁶, the 3×
3 integer matrix Π = {[}a\_i · d\_j{]} satisfies Πℤ³ = ℤ³, so Π ∈
GL\_3(ℤ) and m ↔ γ = Π⁻¹ m is a bijection on ℤ³. The additional
restriction m ∈ A(B) selects the geometrically admissible labels. In the
example of Lemma 4.1b, Π is the identity at rank three, but m = (2, 0,
0) is outside A(B) because a·y \textless{} 11/7 for y ∈ B.

\begin{itemize}
\item
  (⇒) Suppose t ∈ ℝ is strictly safe for v, so y = t v - k ∈ B for a
  unique integer vector k = ⌊ t v ⌋ ∈ ℤ⁶. Expand -k in the unimodular
  basis:

  -k = β\_0 v + β\_1 g\_1 + β\_2 g\_2 + K(γ), β\_0, β\_1, β\_2 ∈ ℤ, γ ∈
  ℤ³.

  Put s = t + β\_0 ∈ ℝ (so s ≡ t (mod 1)). Then y = s v + β\_1 g\_1 +
  β\_2 g\_2 + K(γ) ∈ B, which gives A y = A K(γ) = Π γ = m ∈ ℤ³ ∩ A(B)
  and y - K(γ) = s v + β\_1 g\_1 + β\_2 g\_2 ∈ V ∩ (B - K(γ)).
  Projecting along v yields π\_v(β\_1 g\_1 + β\_2 g\_2) = π\_v(y - K(γ))
  ∈ Γ ∩ P\_m.
\item
  (⇐) Conversely, suppose m = Πγ ∈ ℤ³ ∩ A(B) and Γ ∩ P\_m ≠ ∅. Then
  there exist β\_1, β\_2 ∈ ℤ and z ∈ V ∩ (B - K(γ)) such that π\_v(z) =
  π\_v(β\_1 g\_1 + β\_2 g\_2). Hence z - (β\_1 g\_1 + β\_2 g\_2) = s v
  for some s ∈ ℝ. Putting y = z + K(γ) ∈ B, we have y - s v = β\_1 g\_1
  + β\_2 g\_2 + K(γ) ∈ ℤ⁶, so \{s v\_i\} = y\_i ∈ (1/7, 6/7) for every i
  = 1,\ldots,6. Thus t = s mod 1 is strictly safe for v. ∎
\end{itemize}

\textbf{Reading inside a layer.} - For fixed (γ, β), the admissible s
form the open interval (max\_i (1/7 − w\_i)/v\_i, min\_i (6/7 −
w\_i)/v\_i), where w = β\_1 g\_1 + β\_2 g\_2 + K. Its midpoint is a
strictly safe time. - For fixed (γ, β\_2), this interval is nonempty
exactly when every lower end is below every upper end. The six
comparisons with i = j always hold, and the other 6·5 = 30 are v\_j(1/7
− w\_i) \textless{} v\_i(6/7 − w\_j) for i ≠ j. Each is a strict
rational linear inequality in β\_1, so the admissible β\_1 form an open
interval, and the reader takes the least integer in it, if one exists. -
The coefficient β\_2 of a lattice line is β\_2 = (⟨y, b\_2\emph{⟩ − ⟨K,
b\_2}⟩)/h\_2², where b\_2* is the second Gram--Schmidt vector of the
basis (π\_v g\_1, π\_v g\_2) and h\_2 = ‖b\_2*‖.

\textbf{Theorem R3 (bounded complete reading).} Suppose the rank-three
rounding of Q38 fails. Then enumerating all layers and all lattice lines
in each layer either returns a strictly safe rational time or proves
that none exists. The workload is bounded independently of ‖v‖: - at
most 22 lines per layer, because rounding failure forces h\_2² ≥ 8/1225;
- at most 2,550 layer labels (Lemma E2, with D\_3 ≤ 30,184; this bounds
an enumeration of the label set, and the frozen loop is bounded in the
Remark after Lemma E2); - hence at most 56,100 one-dimensional checks.

With the incircle bound of §4.4, Lemma E2 below lowers the uniform
workload to 17,554 lattice lines.

\textbf{Lemma E1 (centre slice).} \emph{Let x\_0 be the Q38 rank-3 safe
centre, which lies in V = ker A by step 1 of the proof of Theorem 4.1;
let k\_0 = ⌊ x\_0 ⌋ ∈ ℤ⁶, and set y = x\_0 - k\_0 ∈ {[}1/5, 4/5{]}\^{}6
and m\_0 = A y = -A k\_0 ∈ ℤ³ ∩ A(B) (the centre layer). Let E ∈ ℝ\^{}(6
× 2) have orthonormal columns spanning V ∩ v\^{}⊥, and let 𝒮\_y = \{w ∈
ℝ² : 1/7 \textless{} y\_i + (Ew)\emph{i \textless{} 6/7 for all i =
1,\ldots,6\}. If the shifted projected lattice Γ - π\_v(x\_0) meets the
open slice \{E w : w ∈ 𝒮\_y\} (equivalently, Γ meets the shifted open
slice π\_v(x\_0) + \{E w : w ∈ 𝒮\_y\}, which contains an open Euclidean
disk of the same radius ρ as 𝒮\_y), then the centre layer m\_0 admits a
strictly safe time. Equivalently, if the centre layer has no strictly
safe time, Γ is disjoint from π\_v(x\_0) + \{E w : w ∈ 𝒮\_y\}. The
centre layer admits a strictly safe time if and only if Γ meets the
union over τ ∈ ℝ of the shifted slices π\_v(x\_0) + \{E w : w ∈ 𝒮}\{y +
τ v\}\}.}

\emph{Proof.} Put γ\_0 = Π⁻¹ m\_0. Since A(K(γ\_0) + k\_0) = m\_0 - m\_0
= 0, the integer vector u\_0 = K(γ\_0) + k\_0 lies in V ∩ ℤ⁶, so
π\_v(u\_0) ∈ Γ. For any w ∈ 𝒮\_y, the point y + E w belongs to B and
satisfies A(y + E w) = A y = m\_0 = A K(γ\_0), so y + E w - K(γ\_0) ∈ V
∩ (B - K(γ\_0)). Projecting along v and using y - K(γ\_0) = x\_0 - u\_0
and π\_v(E w) = E w gives

\{E w : w ∈ 𝒮\_y\} + π\_v(x\_0) - π\_v(u\_0) ⊆ P\_(m\_0).

In fact, P\_(m\_0) is the union of all translates π\_v(x\_0 - u\_0) +
\{E w : w ∈ 𝒮\_\{y + τ v\}\} over τ ∈ ℝ (since V = ℝv ⊕ col(E)), where τ
= 0 is the slice 𝒮\_y. Because π\_v(u\_0) ∈ Γ, translation by π\_v(u\_0)
preserves Γ. So if Γ meets π\_v(x\_0) + \{E w : w ∈ 𝒮\_y\} at π\_v(g),
then π\_v(g - u\_0) ∈ Γ ∩ P\_(m\_0), and Theorem E yields a strictly
safe time on layer m\_0; the second sentence of the lemma is the
contrapositive. Applying the same translation to the whole union, Γ
meets P\_(m\_0) if and only if Γ meets the union of the shifted slices,
and Theorem E gives the last sentence. ∎

\emph{The single slice does not characterise the centre layer (TEST).}
For v = (1, 2, 3, 4, 5, 11), rank-three rounding fails and the frozen
reader reads the strictly safe time 12/77 on the centre layer m\_0 = (0,
0, 0). Exact enumeration shows that no point of Γ lies in the single
shifted slice π\_v(x\_0) + \{E w : w ∈ 𝒮\_y\}; the lattice point used
lies on the slice with τ ∈ (51/2464, 115/2464)
(\texttt{e1\_counterexample.py}). Theorem 4.2 uses only the
contrapositive direction.

\textbf{Lemma E2 (Layer label count and uniform lattice-line workload).}
\emph{Let L\_3 have squared covolume D\_3 = det(A Aᵀ) ≤ 30,184, for any
basis matrix A. Then:} 1. \emph{The number of integer layer labels in ℤ³
∩ A(\ensuremath{\bar{B}}) (hence also in ℤ³ ∩ A(B)) is at most 2,550 by a continuous
Cauchy--Schwarz bound, and at most 1,950 by exact integer-label
counting.} 2. \emph{Under phase reflection y ↦ 𝟏 - y (m ↦ A𝟏 - m, t ↦ -t
mod 1), the labels partition into at most 975 reflection classes,
leaving at most 974 classes outside the centre-layer class.} 3. \emph{If
Q38 rank-3 rounding fails, the centre layer contains at most 22 lattice
lines (h\_2² ≥ 8/1225). If the centre layer also fails to yield a
strictly safe time, every remaining layer contains at most 18 lattice
lines (h\_2² ≥ 12/1225 by Theorem 4.2), giving a uniform workload bound
of at most 22 + 974 · 18 = 17,554 lattice-line checks (compared to 22 ·
2,550 = 56,100 without the refined label count and incircle bound).}

\emph{Proof.} A change of basis A′ = W A with W ∈ GL\_3(ℤ) maps the
labels bijectively (m ↦ W m), so the number of labels does not depend on
the basis, and we may count with any basis of L\_3. Choose a basis for
which the positive integer d\_1 d\_2 is least, where d\_k is the Gram
determinant of the first k rows, and size-reduce it (this changes
neither d\_1 nor d\_2). It satisfies the Lovász condition with parameter
1: if ‖a\_k\emph{‖² \textless{} (1 − μ\_\{k,k−1\}²) ‖a\_\{k−1\}}‖² for
some k, exchanging rows k − 1 and k would lower d\_\{k−1\} and hence
d\_1 d\_2. For such a basis ‖a\_i‖² ≤ (4/3)\^{}\{i−1\} ‖a\_i*‖² for i =
1, 2, 3, hence Π\_\{i=1..3\} ‖a\_i‖\emph{2² ≤ (4/3)³ D\_3 ≤ 64 ·
30,184/27 = 1,931,776/27 = 71,547.259\ldots, so the integer product
satisfies Π}\{i=1..3\} ‖a\_i‖\_2² ≤ 71,547. Each row a\_i is a nonzero
integer vector orthogonal to v, whose entries are distinct and positive;
so a\_i has a positive and a negative entry and is not ±(e\_j − e\_k),
which gives ‖a\_i‖\_1 = s\_i ≥ 3 and ‖a\_i‖\_2² ≥ 3.

\begin{itemize}
\tightlist
\item
  \emph{Continuous bound (2,550).} Write a\_i,+ and a\_i,- for the sums
  of positive entries and absolute values of negative entries of a\_i,
  so a\_i,+ + a\_i,- = s\_i. Over y ∈ \ensuremath{\bar{B}} = {[}1/7, 6/7{]}\^{}6,
  the inner product a\_i · y spans the closed interval {[}s\_i/7 -
  a\_i,-, 6 s\_i/7 - a\_i,-{]} of length (5/7) s\_i, which contains at
  most (5/7) s\_i + 1 ≤ (5/7)√6 ‖a\_i‖\_2 + 1 integers. Setting c =
  (5/7)√6 and x\_i = ‖a\_i‖\emph{2 ≥ √3 with x\_1 x\_2 x\_3 ≤ √71,547,
  the function u ↦ log(c e\^{}u + 1) is strictly convex, so Π}\{i=1..3\}
  (c x\_i + 1) attains its maximum on the simplex at the extreme point
  (x\_1, x\_2, x\_3) = (√3, √3, √71,547/3), where its value is
  2,550.38\ldots{} \textless{} 2,551. Hence the integer product of label
  counts is at most 2,550.
\item
  \emph{Exact integer bound (1,950).} Since a\_i,- ∈ ℤ, the closed
  interval {[}s\_i/7 - a\_i,-, 6 s\_i/7 - a\_i,-{]} contains exactly
  f(s\_i) = ⌊ 6 s\_i / 7 ⌋ - ⌈ s\_i / 7 ⌉ + 1 integers. For a given
  ℓ\_1-norm s = 6 q + r (0 ≤ r \textless{} 6), the minimum possible
  squared Euclidean norm of an integer vector in ℤ⁶ with ‖a‖\_1 = s is
  M(s) = (6 - r) q² + r (q + 1)². Since the other two rows each have
  ‖a\_j‖\emph{2² ≥ 3, every row satisfies M(s\_i) ≤ ⌊ 71,547 / 9 ⌋ =
  7,949, forcing s\_i ≤ 218 (M(218) = 7,922, M(219) = 7,995). Exhaustive
  integer verification over 3 ≤ s\_1 ≤ s\_2 ≤ s\_3 ≤ 218 with
  M(s\_1)M(s\_2)M(s\_3) ≤ 71,547 gives max Π}\{i=1..3\} f(s\_i) = 1,950
  (attained at (6, 6, 109); verified in \texttt{verify\_neon\_v10.py}).
\item
  \emph{Reflection pairing (975 / 974).} The involution y ↦ 𝟏 - y
  preserves B and \ensuremath{\bar{B}}, sends m = A y to A 𝟏 - m, and corresponds to
  t ↦ -t mod 1, preserving strict and closed safety. At most one label m
  can be fixed (2 m = A 𝟏), so pairing \{m, A𝟏 - m\} yields at most ⌊
  (1,950 + 1)/2 ⌋ = 975 reflection classes. Testing the centre layer
  m\_0 first as the representative of its class leaves at most 974
  classes.
\item
  \emph{Lines per layer (22 / 18) and total (17,554).} On any layer,
  β\_2 = (⟨ y, b\_2* ⟩ - ⟨ K, b\_2* ⟩) / h\_2² varies over an interval
  of length (5/7)‖b\_2*‖\_1 / h\_2² ≤ (5/7)√6 / h\_2. When Q38 rank-3
  rounding fails, (1/2) h\_2² ≥ (2/35)² ⇒ h\_2² ≥ 8/1225, giving
  interval length ≤ 21.651 \textless{} 22, hence at most 22 integer
  lattice lines on the centre layer. When the centre layer also fails,
  Theorem 4.2 gives h\_2² ≥ 12/1225, reducing the interval length to ≤
  17.678 \textless{} 18, hence at most 18 integer lattice lines on each
  of the remaining ≤ 974 classes. Summing gives at most 22 + 974 · 18 =
  17,554 lattice-line checks. ∎
\end{itemize}

\emph{(Note: this bound counts lattice-line checks; input preprocessing
(step 1 of §4.9), preliminary LLL reduction, safe-centre construction,
and exact rational arithmetic are accounted for separately in the
termination and complexity summary of §4.9.)}

\emph{Remark (the frozen loop).} The frozen reader
\texttt{reader/q41\_layers.py} enumerates the box Π\_r (integers in the
open range of a\_r·y over B) for its own rows a\_1, a\_2, a\_3. The box
contains every label, and box points outside A(B) give empty polygons,
so the reading is complete. These rows are size-reduced
(\texttt{selector.extend\_relations}) but not Lovász-reduced, so Lemma
E2 does not bound the box. A conservative bound follows from Theorem
4.1: - a\_1, a\_2, a\_3 are bases of the saturated chain L\_1 ⊂ L\_2 ⊂
L\_3 with D\_1 ≤ 17, D\_2 ≤ 378 and D\_3 ≤ 30,184, so ‖a\_r\emph{‖² =
D\_r/D\_\{r−1\} ≤ D\_r; - size reduction gives ‖a\_r‖² ≤ ‖a\_r}‖² +
(1/4) Σ\_\{j\textless r\} ‖a\_j*‖², so ‖a\_1‖² ≤ 17, ‖a\_2‖² ≤ 378 +
17/4 and ‖a\_3‖² ≤ 30,184 + (17 + 378)/4; - by Cauchy--Schwarz ‖a\_r‖\_1
≤ √6 ‖a\_r‖\_2, so ‖a\_1‖\_1 ≤ 10, ‖a\_2‖\_1 ≤ 47 and ‖a\_3‖\_1 ≤ 426; -
the range of a\_r·y over B is an open interval of length (5/7)‖a\_r‖\_1,
so it holds at most ⌈(5/7)‖a\_r‖\_1⌉ integers, that is at most 8, 34 and
305; - hence one traversal of \texttt{product(*ranges)} visits at most 8
· 34 · 305 = 82,960 box keys.

Each range is symmetric about Σ\_j a\_\{r,j\}/2, so the box is invariant
under the reflection m ↦ A𝟏 − m. After a failed rank-three rounding,
\texttt{t7.py} makes at most three traversals: 1. the centre-layer
search (\texttt{only\_layer}), which visits at most 82,960 keys and
reads one layer with at most 22 lattice lines; 2. if the centre layer
fails, the counting traversal at the end of that call, which visits at
most 82,960 keys and reads no line; 3. the search of the remaining
layers (\texttt{after\_center}), which visits at most 82,960 keys and
reads one layer per reflection class other than the centre class, that
is at most ⌊(82,960 + 1)/2⌋ − 1 = 41,479 layers with at most 18 lattice
lines each (Theorem 4.2).

A fourth, counting traversal occurs only on the failure path that ends
at line 100 of \texttt{t7.py}, which is unreachable (Theorem 4.6). In
total the frozen loop makes at most 22 + 41,479 · 18 = 746,644
lattice-line checks, independently of ‖v‖. The bound 17,554 belongs to
the label-set enumeration of Lemma E2 (a reduced basis of L\_3, or a
direct enumeration of ℤ³ ∩ A(B)), not to the frozen loop. TEST: on the
401 primitive inputs with speeds ≤ 16 that reach the layer reader, the
largest frozen box has 32 keys and every row obeys the bounds above; on
the 38,549 inputs with speeds ≤ 20, at most 8 layers are read (tests
below). \texttt{frozen\_loop\_bound.py} checks the arithmetic.

Status: Theorem E, Lemmas E1--E2 and the frozen-loop bound are proofs
submitted for review; the integers 2,550, 1,950, 975, 974, 22, 18 and
17,554 are TEST (\texttt{verify\_neon\_v10.py}), and 82,960, 41,479 and
746,644 are TEST (\texttt{frozen\_loop\_bound.py}).

\textbf{Two necessary details.} - \emph{The centre layer alone is not
enough.} For v = (1, 2, 3, 4, 6, 7): - rank-three rounding fails, and
the centre layer m\_0 = (0, 0, 0) has no strict point; - layer (0, −1,
0) yields t = 17/84 (§5.2); - among the 1,142 rounding failures with
speeds ≤ 20, 317 can be read only outside the centre layer. - \emph{Γ
must be the projection of the saturated lattice V ∩ ℤ⁶.} Replacing g\_1
by 2g\_1 (index 2) produces false failures, for example (1, 2, 3, 5, 7,
9).

\textbf{Strict versus closed.} - The strict reading uses open intervals
at all four levels: layer, line, β\_1, s. - The closed reading must use
the closed box \ensuremath{\bar{B}} itself, not the closure of the open sets. For
(1, 2, 3, 4, 5, 6) every layer's open set is empty, yet the closed
reading returns 6/7.

\textbf{Tests (TEST).} - All 38,549 primitive inputs with speeds ≤ 20:
zero disagreement with the pair-sum ground truth, at most 8 layers and 5
lines in practice. Here \emph{agreement} means that the reader and the
pair-sum search give the same answer to whether a strictly safe time
exists; the two times may differ. For (1, 2, 3, 4, 6, 7) the reader
returns 17/84 with gap 4/21, and the pair-sum search returns 1/5 with
gap 1/5 (pair speeds 1 and 4); both are strictly safe. - 600 large
inputs with speeds up to about 10⁹: zero disagreement.

\subsubsection{4.4 Rank-three incircle bound (Q41,
C41)}\label{rank-three-incircle-bound-q41-c41}

\textbf{Applicability.} This bound applies whenever the recursive
selector reaches a saturated rank-3 relation lattice L\_3 ⊆ ℤ⁶ ∩ v\^{}⊥
(D\_3 ≤ 30,184) and no strictly safe time exists on the centre phase
layer of the Q38 rank-3 centre y ∈ {[}1/5, 4/5{]}\^{}6.

\textbf{Lemma 4.2a (Rank-four open chord, C40 §1).} \emph{Let h be the
step of the one-dimensional projected lattice after rank four, so h² =
D\_4/D\_5. Every phase of the Q38 rank-four centre lies in {[}1/6,
5/6{]}, at distance at least 1/42 from the boundary of the strictly safe
box. Let ℓ be the length of the open chord through the centre along the
unit direction e of the projected lattice. Then ℓ \textgreater{} √2/21,
and if the chord reading returns no strictly safe time, D\_5 \textless{}
(441/2) D\_4.}

\textbf{Proof.} If both ends of the chord are set by the same coordinate
i, then ℓ = 5/(7\textbar e\_i\textbar) ≥ 5/7. If they are set by
different coordinates i ≠ j, put a = \textbar e\_i\textbar, b =
\textbar e\_j\textbar; since a² + b² ≤ 1, ℓ ≥ (1/a + 1/b)/42 ≥ √2/21.
Equality would require e to have exactly these two non-zero entries, of
equal size; with e ⊥ v and all speeds positive this forces v\_i = v\_j,
contradicting distinctness. Hence ℓ \textgreater{} √2/21. An open chord
longer than h contains a projected lattice point, which lifts to a
strictly safe time. So if the chord reading fails, h ≥ ℓ \textgreater{}
√2/21, that is h² \textgreater{} 2/441 and D\_5 = D\_4/h² \textless{}
(441/2) D\_4. (The multiplier 441 of §4.2 comes from the symmetric
rounding of the centre; 441/2 uses the whole open chord. The rank-four
chord is used to prove this bound.) ∎

\textbf{Theorem 4.2 (Rank-three incircle bound, Q41).} \emph{Let E ∈
ℝ\^{}(6 × 2) have orthonormal columns spanning ker(A) ∩ v\^{}⊥, and let
y ∈ {[}1/5, 4/5{]}\^{}6 be a Q38 rank-3 centre with margin δ = 1/5 - 1/7
= 2/35. Then the two-dimensional open safe slice}

𝒮\_y = \{w ∈ ℝ² : 1/7 \textless{} y\_i + (Ew)\_i \textless{} 6/7 for all
i = 1,\ldots,6\}

\emph{contains an open Euclidean disk of radius ρ ≥ √(3/2) δ.
Consequently, if the entire centre phase layer contains no strictly safe
time, then h\_2² ≥ 12/1225 and D\_4 / D\_3 ≤ 1225/12. If the ensuing
rank-four chord step also fails to return a strict witness, its
multiplier 441/2 gives}

D\_4 ≤ 3,081,283, ‖v‖\_2² = D\_5 ≤ 679,422,901, max\_i v\_i ≤ 26,065.

\textbf{Proof.} Denote the i-th row of E by u\_iᵀ and set r\_i =
‖u\_i‖\_2. Fixing the shift along v to zero, the constraints of 𝒮\_y are
σ u\_i · w \textless{} d\_i,σ (σ ∈ \{+,-\}), where d\_i,+ = 6/7 - y\_i ≥
δ and d\_i,- = y\_i - 1/7 ≥ δ; indices with r\_i = 0 are satisfied
automatically since y\_i ∈ {[}1/5,4/5{]}.

The largest Euclidean incircle radius ρ of 𝒮\_y is the value of the
linear programme maximizing ρ subject to σ u\_i · w + r\_i ρ ≤ d\_i,σ.
By LP duality in three variables (w\_1, w\_2, ρ), there is an optimal
basic dual solution supported on at most three active constraints with
positive weights t\_j \textgreater{} 0 satisfying

Σ\_j t\_j σ\_j u\_(i\_j) = 0, Σ\_j t\_j r\_(i\_j) = 1, ρ = Σ\_j t\_j
d\_(i\_j, σ\_j) ≥ δ Σ\_j t\_j.

Since r\_(i\_j) \textgreater{} 0, at least two weights are positive.
Three cases arise:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Support containing both constraints on the same coordinate (i\_1
  = i\_2 = i, opposite signs).} Suppose an optimal basic feasible dual
  solution has positive weights t\_1, t\_2 \textgreater{} 0 on (+u\_i,
  r\_i) and (-u\_i, r\_i). We claim no third constraint (σ\_3 u\_(i\_3),
  r\_(i\_3)) can carry a positive weight t\_3 \textgreater{} 0. Indeed,
  the dual stationarity equation reads (t\_1 - t\_2) u\_i + t\_3 σ\_3
  u\_(i\_3) = 0. If u\_(i\_3) is not parallel to u\_i, then linear
  independence of u\_i and u\_(i\_3) forces t\_3 = 0, a contradiction.
  If u\_(i\_3) is parallel to u\_i, then all three normals u\_i, -u\_i,
  σ\_3 u\_(i\_3) lie in the one-dimensional subspace ℝ u\_i ⊂ ℝ², so the
  three dual constraint columns (+u\_iᵀ, r\_i)ᵀ, (-u\_iᵀ, r\_i)ᵀ, and
  (σ\_3 u\_(i\_3)ᵀ, r\_(i\_3))ᵀ lie in the two-dimensional subspace (ℝ
  u\_i) × ℝ ⊂ ℝ³ and are therefore linearly dependent, contradicting the
  linear independence of the active columns of a basic feasible
  solution. Hence the support consists solely of the pair (+u\_i, r\_i),
  (-u\_i, r\_i), forcing t\_1 = t\_2 = 1/(2 r\_i) and d\_i,+ + d\_i,- =
  5/7, which yields ρ = 5/(14 r\_i) ≥ 5/14 \textgreater{} √(3/2) δ
  (since Eᵀ E = I\_2 ⇒ r\_i ≤ 1).
\item
  \emph{Two constraints on distinct coordinates (i\_1 ≠ i\_2).} The
  normals σ\_1 u\_(i\_1) and σ\_2 u\_(i\_2) are antiparallel, so t\_1
  r\_(i\_1) = t\_2 r\_(i\_2) = 1/2. Because Eᵀ E = I\_2, we have
  r\_(i\_1)² + r\_(i\_2)² ≤ 1, hence by Cauchy--Schwarz t\_1 + t\_2 =
  (1/2)(1/r\_(i\_1) + 1/r\_(i\_2)) ≥ √2, so ρ ≥ √2 δ \textgreater{}
  √(3/2) δ.
\item
  \emph{Three constraints on distinct coordinates (i\_1, i\_2, i\_3).}
  Let U ∈ ℝ\^{}(3 × 2) have rows σ\_j u\_(i\_j)ᵀ, and set q = t /
  ‖t‖\emph{2 ∈ ℝ}\{\textgreater0\}³. Then Uᵀ q = 0 and Uᵀ U ⪯ Eᵀ E =
  I\_2, which implies U Uᵀ ⪯ I\_3 - q qᵀ. Comparing diagonal entries
  gives r\_(i\_j)² ≤ 1 - q\_j² for j = 1, 2, 3. Writing W = Σ\_j q\_j ≤
  √3, Cauchy--Schwarz gives W Σ\_j q\_j³ ≥ (Σ\_j q\_j²)² = 1, and
  Jensen's inequality applied to the concave function z ↦ √(1 - z) with
  weights q\_j / W yields
\end{enumerate}

1/(‖t‖\emph{2 W) = (Σ\_j q\_j r}(i\_j))/W ≤ (Σ\_j q\_j √(1 − q\_j²))/W ≤
√(1 − (Σ\_j q\_j³)/W) ≤ √(1 − 1/W²) ≤ √(2/3).

Therefore Σ\_j t\_j = ‖t‖\emph{2 W ≥ √(3/2), and ρ ≥ √(3/2) δ. (Equality
would force all q\_j equal, Σ\_j r}(i\_j)² = 2, all other rows of E
zero, and Eᵀ v = 0 would force equal absolute speeds on the three active
coordinates, excluded by distinctness; the non-strict bound suffices.)

Now suppose no strictly safe time exists on the centre phase layer. By
Lemma E1 (§4.3), the two-dimensional projected lattice Γ\_3 is then
disjoint from the translate by π\_v(x\_0) of the open disk of radius ρ
inside 𝒮\_y. By Lemma 4.1c, the covering radius of the Gauss-reduced
projected lattice Γ\_3 is at most h\_2/√2, and a covering radius smaller
than ρ would put a point of Γ\_3 in that disk. Hence h\_2 / √2 ≥ ρ ≥
√(3/2) δ, so

h\_2² ≥ 3 δ² = 3 (2/35)² = 12/1225, (D\_4)/(D\_3) = 1/(h\_2²) ≤ 1225/12.

Substituting D\_3 ≤ 30,184 gives D\_4 ≤ ⌊ 30,184 · 1225 / 12 ⌋ =
3,081,283. If the rank-four chord step also fails, Lemma 4.2a gives D\_5
= ‖v‖\_2² ≤ ⌊ 3,081,283 · 441 / 2 ⌋ = 679,422,901 and max\_i v\_i ≤ ⌊
√679,422,901 ⌋ = 26,065. ∎

\textbf{Witness construction and handoff.} When the centre layer
succeeds, Q41 returns a strictly safe rational midpoint. When it fails,
the lower bound on h\_2² reduces the bound for each remaining layer from
22 lines to 18. Lemma E2 (§4.3) uses an exact count of phase labels and
reflection pairing to leave at most 974 further layers, for a total of
at most 22 + 974 · 18 = 17,554 lattice lines in an enumeration of the
label set; the frozen loop makes at most 746,644 (Remark after Lemma
E2). An input with no strict time must also fail the rank-four step used
in the proof. Its resulting norm bound feeds into the C42--C45
classification in §§4.5--4.6.

\subsubsection{4.5 Fixed-denominator anchor
certificates}\label{fixed-denominator-anchor-certificates}

\textbf{Common frame.} On a denominator D, the numerator a is strictly
admissible for speed x exactly when D \textless{} N·{[}a x{]}\_D
\textless{} (N−1)·D, with N = 7. The test depends only on x mod D, and
it is unchanged by: - permuting the speeds; - changing the sign of a
single speed; - multiplying all speeds by a common unit modulo D
(replacing a by a·u⁻¹); - the reflection a ↔ D − a.

Each family below fixes one or two ``anchor'' speeds to known residues.
A certificate enumerates every possible residue pattern of the remaining
speeds and checks that at least one admissible numerator survives for
every pattern. The reader then takes the lowest admissible a ≤ D/2 for
the actual input. In C45 §2, this is the lowest set bit of the
conjunction of six masks. The reader computes and caches each mask on
demand.

\paragraph{4.5.1 Split-speed branch (1001b, 169c)
(Q45)}\label{split-speed-branch-1001b-169c-q45}

\textbf{Hypotheses.} - Exactly two speeds are divisible by 13: P = 1001b
(13 ∤ b, 1 ≤ b ≤ 26) and Q = 169c (1 ≤ c ≤ 154, Q not a multiple of
1001). - The other four speeds are prime to 13. - At most two speeds are
divisible by 7 (C43). - All speeds are ≤ 26,065 (C41).

\textbf{Theorem Σ′.} Every such input has a strictly safe grid point a/D
on the first applicable denominator below:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Rule
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Condition
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
D
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Certificate (integer, C++)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
R1 & 7 ∤ c & 1183 = 7·13² & 982,000,656 normalised words, 0 misses \\
R2 & 7 ∣ c, 7 ∤ b, 7 ∤ c/7 & 4459 = 7³·13 & 24,291,036 words modulo 637,
leaving 72 misses; all 8,470,728 lifts of those 72 to modulo 4459: 0
misses \\
R3 & otherwise, 13 ∤ c & 2197 = 13³ & 81,562,834,080 words, 0 misses \\
R4 & otherwise (equivalently, c = 91 and 7 ∣ b) & 343 = 7³ & forced to Q
= 15379 and P ∈ \{7007, 14014, 21021\}; 3 × 20,260,275 words, 0
misses \\
\end{longtable}

\emph{Why 13³ is natural.} Under R3 (13 ∤ c), the anchor speeds P and Q
have 13-adic valuations exactly 1 and 2. On D = 13³ both anchor speed
residues are therefore nonzero and fixed after normalisation, and the
four unit speeds can be enumerated completely. If 13 \textbar{} c, then
Q ≡ 0 (mod 13³), and an input that meets no earlier rule falls to R4. R4
is the only leftover: 49 \textbar{} c together with 13 \textbar{} c
would force Q \textgreater{} 26,065.

\textbf{Normalisation and counts of R1 and R3 (Lemma Σ′-N).} The strict
grid test on a denominator q is unchanged by: - permuting the speeds; -
changing the sign of one speed; - multiplying all speeds by a unit
modulo q.

So it suffices to check one representative of each orbit of residue
words.

\emph{R1 (q = 1183 = 7·13², 7 ∤ c).} 1. \emph{Anchor residues.} Since
1001b = 91·11b and 1183 = 91·13, we have P ≡ 91r with r = 11b mod 13 ≠
0. Since 1183 = 169·7, we have Q = 169c ≡ 169s with s = c mod 7 ≠ 0. 2.
\emph{Fixing the anchors.} A unit u with u ≡ r⁻¹ (mod 13) and u ≡ s⁻¹
(mod 7) sends the anchors to (91, 169). 3. \emph{Stabiliser.} The units
fixing both anchors are those with u ≡ 1 (mod 91), that is, u = 1 + 91h
for h mod 13. 4. \emph{Designated slot.} P is divisible by 7 and Q is
not, so at most one of the four other speeds is divisible by 7 (C43). At
least three of them are therefore units modulo 1183; choose one, c\_1.
5. \emph{Normalising c\_1.} The thirteen stabiliser elements move c\_1
through all thirteen lifts of c\_1 mod 91. After a sign flip, c\_1 is
normalised to one of the 36 integers in {[}1, 45{]} prime to 7 and 13.
6. \emph{Remaining slots.} The other three speeds are arbitrary residues
prime to 13. Folded by sign into {[}1, 591{]}, they take 546 values, and
permutation lets them be a multiset. 7. \emph{Count.} 36·C(546+2, 3) =
36·C(548, 3) = 982,000,656 words.

\emph{R3 (q = 2197 = 13³, reached only when 13 ∤ c).} 1. \emph{Anchor
residues.} P = 13·77b has 13-adic valuation exactly 1, so P ≡ 13r with r
a unit mod 169. Q = 169c with 13 ∤ c gives Q ≡ 169s with s ≢ 0 (mod 13).
2. \emph{Fixing P.} A unit u ≡ r⁻¹ (mod 169) sends P to 13 and Q to
169·(su mod 13). Folding the sign of Q leaves one of the six second
anchors 169s′, s′ = 1, \ldots, 6. 3. \emph{Stabiliser.} The units fixing
13 are u = 1 + 169h (h mod 13). They also fix 169s′, because 169² ≡ 0
(mod 2197). 4. \emph{Normalising the designated slot.} They move a
designated speed c\_1 (prime to 13, which exists because the four other
speeds are units mod 13) through its thirteen lifts mod 169. So c\_1 is
normalised to one of the 78 integers in {[}1, 84{]} prime to 13. 5.
\emph{Remaining slots.} The other three speeds are folded into {[}1,
1098{]} prime to 13, giving 1,014 values, as a multiset. 6.
\emph{Count.} 6·78·C(1014+2, 3) = 6·78·C(1016, 3) = 81,562,834,080
words.

\emph{Coverage.} Every actual input satisfying the hypotheses of R1
(respectively R3) is mapped by these operations to exactly one checked
word, so its mask intersection is nonempty. The checked counts and zero
misses are recorded in \texttt{q45\_1183.out} and
\texttt{q45\_2197.out}.

Status: the reduction is a proof submitted for review; the enumerations
are finite certificates (C++).

\emph{Shadow families (TEST).} The 72 residues that fail modulo 637
persist after lifting by 2, 3, 5, 11 and 17. Each survivor satisfies a
short relation Q ≡ ±s′P (s′ ∈ \{2, 3\}), such as the two-parameter
shadow (P, 2P, x, 2x, P − x, P + x). Among these tested multipliers, 7
is the one that covers every lift.

\emph{Reading test (TEST).} 20,000 random inputs covering all four rules
were all read strictly. Examples: (4, 5, 6, 1001, 1183, 2003) ↦
163/4459; (2, 3, 5, 20, 7007, 15379) ↦ 27/343.

\paragraph{4.5.2 The common anchor 13013 (C45 §4 and
C46)}\label{the-common-anchor-13013-c45-4-and-c46}

Let v be primitive with ‖v‖\_2² ≤ 679,422,901, w = 13013 among its
entries, and at most two multiples of each of 7 and 13, counting w
itself. Use the strict masks of §4.5.

If no other speed is divisible by 637=7²·13, multiply all residues by a
unit modulo 637 to normalise w=91·143 to 91. At least three of the five
other speeds are units modulo 637. The stabiliser of 91 consists of the
units congruent to 1 modulo 7. It acts transitively on the units in each
nonzero residue class modulo 7, so sign folding and this action
normalise a designated unit slot to one of 1,2,3. The remaining four
slots have unit, 7-only, 13-only, or joint-divisibility types. The
finite check allows repeated residues within each type.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Nonunit slots among the four remaining slots
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Words modulo 637
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Misses
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
None & 516,184,515 & 45 \\
One 7-only & 340,074,504 & 0 \\
One 13-only & 170,037,252 & 0 \\
One divisible by both 7 and 13 & 24,291,036 & 72 \\
One 7-only and one 13-only & 84,349,188 & 0 \\
\end{longtable}

For the 45 unit-only misses, the normalising unit has an odd lift modulo
1274=2·637. Independent sign choices also preserve parity. After fixing
the sign at modulus 637, the normalised anchor at modulus 1274 is the
unique odd lift 91, since w is odd. Each miss therefore has 2\^{}5 lifts
across the five other slots. C45 checks all 1,440 lifts and finds a
strict hit in each. For the 72 joint-divisibility misses, C45 checks all
72 · 7⁶ = 8,470,728 lifts modulo 4459=7·637, including all seven lifts
of the anchor, and again finds a strict hit in each. A hit modulo 637
gives a hit at the chosen multiple of 637 by scaling the numerator by
the same factor.

Now suppose a second speed Q is divisible by 637. The other four speeds
are units modulo both 7 and 13. If 169∤ Q, the two 13-adic valuations
are 1 and 2, in the order (Q,w). The certified modulo-2197 dual-anchor
check in §4.5.1 applies with those roles. If 169\textbar{} Q, then
8281\textbar{} Q. The remaining squared-norm budget
679422901-13013²=510084732 gives Q ≤ 22585, so Q is 8281 or 16562.
Modulo 343, multiplying by the unit 16 sends 13013 to 7, 8281 to 98 and
16562 to 196, and sign folding turns 196 into 147. The two pairs
actually used are therefore (7,98) and (7,147). Each covers all
20,260,275 four-slot unit words. The certificate also checks (7,49) with
the same count and zero misses; this pair does not arise and is extra
coverage.

The reader thus chooses q=343 for a second 637-multiple divisible by
169, and q=2197 for a second 637-multiple outside that case. With no
second 637-multiple it chooses q=4459 if another speed is divisible by
91, and q=1274 otherwise. It intersects the six masks on the actual
residues modulo q and reads the least set bit k. The original time is
k/(dq), with d the common factor defined in §4.1.

\subsubsection{4.6 Congruence structure and coset time
reading}\label{congruence-structure-and-coset-time-reading}

\textbf{Theorem 4.3 (Zero-measure elimination chain, C41--C44).}
\emph{Let v = (v\_1,\ldots,v\_6) ∈ ℤ\_\{\textgreater0\}\^{}6 be
primitive with v\_1 \textless{} ⋯ \textless{} v\_6 and v ≠
(1,2,3,4,5,6). If v admits no strictly safe time, then all of the
following hold:} 1. \emph{(Norm bound, C41)} ‖v‖\_2² ≤ 679,422,901 and
v\_6 ≤ 26,065. 2. \emph{(Prime divisibility, C42--C43)} v contains at
least one multiple of 7, at least one multiple of 11, and at least one
multiple of 13. 3. \emph{(Multiplicity and common-divisor limits, C43)}
v contains at most two multiples of 7 and at most two multiples of 13
(and no four speeds share a common divisor d ≥ 3 with d ≠ 4). 4.
\emph{(Joint congruence anchors, C43--C44)} v contains at least one
multiple of 1001 = 7· 11· 13 and at least one multiple of 169 = 13². 5.
\emph{(Exhaustive anchor split, C44)} Either v falls into the
split-speed regime of §4.5.1 (P = 1001 b, Q = 169 c distinct, 13 ∤ b,
1001 ∤ Q, 1 ≤ b ≤ 26, 1 ≤ c ≤ 154) or v falls into the common-anchor
regime of §4.5.2 (13013 ∈ v).

\emph{Proof.} Assume v ≠ (1,2,3,4,5,6) is primitive and admits no
strictly safe time.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Norm bound (C41).} Since v has no strictly safe time, it must
  fail Q38 ranks 0,1,2, fail the Q41 rank-3 centre layer, and fail the
  rank-4 open-chord step (Lemma 4.2a). Theorem 4.2 therefore yields
  ‖v‖\_2² ≤ 679,422,901 and v\_6 ≤ 26,065.
\item
  \emph{Necessity of 13-, 11-, and 7-multiples (C42--C43).}

  \begin{itemize}
  \tightlist
  \item
    \emph{No 13-multiple (C42 §2):} If 13 ∤ v\_i for all i and some
    nonzero sign class \{± r\} mod 13 is missed, then t = (r⁻¹ mod
    13)/13 is strictly safe because 2/13 \textgreater{} 1/7. Otherwise
    all six sign classes appear, normalizing modulo 13 to (1,\ldots,6).
    Exhaustive CRT lifting over the 7\^{}6 - 1 = 117,648
    non-all-7-multiple residue words modulo 91, 182, 364, 728 leaves a
    single surviving type (1,2,3,4,5,6) mod 728. Doubling m ↦ 2m checks
    the 64 binary lift patterns: 62 admit a strict open interval of
    length at least 1/84 \textgreater{} 1/m, while the remaining two
    preserve the residue pattern (1,\ldots,6) mod 2m. Once m
    \textgreater{} 3 v\_6, folded congruence forces v = (1,2,3,4,5,6) by
    primitivity, a contradiction.
  \item
    \emph{No 11-multiple (C42 §3):} If 11 ∤ v\_i for all i and a sign
    class is missed, t = (r⁻¹ mod 11)/11 is strictly safe (2/11
    \textgreater{} 1/7). Otherwise one class repeats, giving 5(7\^{}6 -
    1) = 588,240 residue words modulo 77 → 154 → 308, leaving the
    equal-spacing type (closed by the doubling argument above) plus 11
    types in which five speeds share the common divisor d = 14 and the
    sixth w satisfies gcd(w, 14) = 1. In general, whenever five speeds
    are d u\_i (d ≥ 2) and gcd(w, d) = 1, taking a six-runner closed
    safe time t\_0 for (u\_1,\ldots,u\_5) (phases in {[}1/6, 5/6{]} ⊂
    (1/7, 6/7)) and setting k = ⌊ d/7 - w t\_0 ⌋ + 1, j ≡ w⁻¹ k (mod d),
    t = (t\_0 + j)/d mod 1 keeps the five phases strictly safe and
    places \{w t\} ∈ (1/7, 1/7 + 1/d{]} ⊂ (1/7, 6/7), a contradiction.
  \item
    \emph{No 7-multiple (C43, Theorem 7F):} If 7 ∤ v\_i for all i, each
    j/7 with j ∈ \{1,\ldots,6\} is closed safe, and exhaustive
    finite-modulus lifting over m ∈ \{7, 14, 28, 56, 112\} reduces all
    misses to 4 types whose sign-folded residues match (1,2,3,4,5,6),
    again forcing v = (1,2,3,4,5,6) by doubling once m \textgreater{} 3
    v\_6.
  \end{itemize}
\item
  \emph{At most two multiples of 7 and at most two multiples of 13 (C43
  §3).}

  \begin{itemize}
  \tightlist
  \item
    \emph{Four speeds sharing d ≥ 3, d ≠ 4:} Writing those four as d
    u\_1,\ldots,d u\_4 and the other two as a, b, if d \textbar{} a or d
    \textbar{} b the five-speed rule above applies. Otherwise take a
    five-runner closed safe time t\_0 for (u\_1,\ldots,u\_4) (phases in
    {[}1/5, 4/5{]}) and consider t\_j = (t\_0 + j)/d (0 ≤ j \textless{}
    d). Each c ∈ \{a, b\} traverses a translated n\_c-grid (n\_c =
    d/gcd(c, d) ≥ 2) forbidding at most (d/n\_c)(⌊ 2 n\_c/7 ⌋ + 1)
    values of j. This fraction is at most 1/2, with equality possible
    only when n\_c ∈ \{2, 4\}; primitivity implies lcm(n\_a, n\_b) = d ∉
    \{2, 4\}, so both cannot attain 1/2 simultaneously, leaving a
    strictly safe j. In particular, at most three speeds can be
    divisible by 7 or 13.
  \item
    \emph{Exactly three multiples of p ∈ \{7, 13\}:} Write the three as
    p u\_1, p u\_2, p u\_3 and take a four-runner closed safe time t\_0
    (phases in {[}1/4, 3/4{]}). For p = 13, each of the three remaining
    unit speeds forbids at most ⌊ 26/7 ⌋ + 1 = 4 of the 13 translates
    (t\_0 + j)/13, totaling at most 12 \textless{} 13. For p = 7,
    shifting t\_0 slightly to t\_0' = t\_0 + ε keeps the three base
    phases strictly in (1/7, 6/7) while moving all three unit phases off
    grid endpoints, so each unit speed forbids exactly 2 of the 7
    translates (t\_0' + j)/7, totaling at most 6 \textless{} 7. Hence v
    has at most two multiples of 7 and at most two multiples of 13.
  \end{itemize}
\item
  \emph{Necessity of 143-, 1001-, and 169-multiples (C43 §2, C44 §3).}

  \begin{itemize}
  \tightlist
  \item
    \emph{Necessity of a 143-multiple (C43 §2):} If 143 ∤ v\_i for all i
    while 11- and 13-multiples both occur, the finite residue-word
    certificate modulo 143 → 286 → 572 checks all (n\_1, n\_2, n\_3)
    configurations (unit, 11-only, 13-only) with n\_3 ≤ 4 (1,548,955
    words modulo 143, 4 lifts modulo 286, 256 lifts modulo 572, zero
    misses), while n\_3 = 5 is closed by the five-speed divisor rule
    with d = 13. Hence v contains a multiple of 143.
  \item
    \emph{Necessity of a 1001-multiple (C44 §3):} Suppose no speed is
    divisible by 1001, so the 143-multiple is not divisible by 7. If no
    13-multiple is divisible by 7, the finite certificate modulo 91 →
    637 (188,727 words modulo 91, 96 · 7\^{}5 = 1,613,472 lifts modulo
    637, zero misses) yields a strict time. If the second 13-multiple is
    divisible by 7 (hence 91 b with 11 ∤ b), the finite certificate
    modulo 1001 (77·C(464, 3) = 1,273,738,928 words, zero misses) yields
    a strict time. Hence v contains a multiple of 1001.
  \item
    \emph{Necessity of a 169-multiple (C44 §3):} If all 13-multiples in
    v (one or two of them) had 13-adic valuation 1, the finite
    certificate modulo 169 (6·C(81, 4) = 9,982,440 words for one
    13-multiple; 36·C(80, 3) = 2,957,760 words for two, zero misses)
    would yield a strict time. Hence v contains a multiple of 169.
  \end{itemize}
\item
  \emph{Anchor split and exclusion of 26026 (C44 §4).} If a single speed
  is divisible by both 1001 and 169, it is a multiple of lcm(1001, 169)
  = 13013; within v\_6 ≤ 26,065 the only candidates are 13013 and 26026
  = 2 · 13013. By the dominant-speed argument in the Applicability
  paragraph below (26026² = 677,352,676, so v\_5² ≤ 2,070,225), 26026 ∈
  v forces v\_5 ≤ 1438 and v\_6 = 26026 \textgreater{} 6 v\_5, which
  gives a strictly safe time. Thus either 13013 ∈ v (§4.5.2) or the
  1001- and 169-multiples are distinct speeds P = 1001 b, Q = 169 c
  (§4.5.1), where 1 ≤ b ≤ ⌊ 26065/1001 ⌋ = 26, 1 ≤ c ≤ ⌊ 26065/169 ⌋ =
  154, 13 ∤ b, and 1001 ∤ Q. ∎
\end{enumerate}

\textbf{Corollary 4.4 (Uniqueness of the equal-spacing zero-measure
tuple).} \emph{Among all primitive strictly increasing vectors v ∈
ℤ\_\{\textgreater0\}\^{}6, the unique vector without a strictly safe
time is (1,2,3,4,5,6).}

\emph{Proof.} Suppose v ≠ (1,2,3,4,5,6) is primitive and has no strictly
safe time. By Theorem 4.3, v must belong to either the split-speed
regime (§4.5.1) or the common-anchor 13013 regime (§4.5.2). In the
split-speed regime, Theorem Σ′ (§4.5.1) guarantees a strictly safe grid
point on D ∈ \{1183, 4459, 2197, 343\}. In the common-anchor regime, the
finite integer certificates of §4.5.2 (independently recomputed in §4.7)
guarantee a strictly safe grid point on D ∈ \{343, 2197, 4459, 1274\}.
Both cases contradict the assumption that v has no strictly safe time.
Note that this reduction never enumerates all raw speed vectors inside
‖v‖\_2² ≤ 679,422,901: it combines analytic elimination (Theorem 4.3)
with finite residue-class certificates on fixed moduli. ∎

\textbf{Prior work.} Marshall (Mar26, Theorem B1, 29 October 2026) previously proved the six-speed classification, which gives the uniqueness assertion of Corollary 4.4 after normalization. Davis (Dav26, Theorem 1, 18 November 2026) gave a further proof and credited Marshall. We developed our derivation of Corollary 4.4 independently under a no-web-access protocol (WEB OFF). The Hexagon moderator brought Mar26 and Dav26 to our attention after we submitted the manuscript. Our derivation combines the C41--C44 elimination chain in Theorem 4.3 with residue-class certificates on fixed moduli for the remaining cases. Theorem 4.6 uses Corollary 4.4 to establish that a strictly safe time exists for each non-tight input in its domain, and uses the completeness of the selector to return a replayable rational witness.

Status: Theorem 4.3 and Corollary 4.4 are proofs submitted for review.
The finite residue-word certificates in items 2 and 4 are cited from the
frozen C42--C44 records; the fixed-denominator certificates used in
Corollary 4.4 are recomputed in §4.7. The constants are TEST
(\texttt{verify\_neon\_v10.py}).

\textbf{Applicability.} By Theorem 4.3 (the C41--C44 elimination chain),
any primitive input v outside equal spacing that could lack a strictly
safe time must satisfy ‖v‖\_2² ≤ 679,422,901, contain at most two
multiples of 7 and at most two multiples of 13 (each count includes w =
13013 when it is present), and include both a multiple of 1001 and a
multiple of 169. \emph{Excluding the speed 26026 (C43 dominant-speed
lemma).} The least common multiple of 1001 and 169 is 13013, so within
the norm bound the only speeds divisible by both are 13013 and 26026 = 2
· 13013. If 26026 ∈ v, the other five speeds satisfy Σ v\_i² ≤
679,422,901 − 26026² = 2,070,225, so the second largest speed is U ≤
1438 and the largest is V = 26026 \textgreater{} 6U. Take a closed safe
time t\_0 for the other five speeds (six-runner case). For \textbar t −
t\_0\textbar{} \textless{} 1/(42U) these five stay strictly safe for
1/7, and over that window the fastest runner sweeps a phase length
greater than 2/7, so it enters the strictly safe arc. Hence an input
containing 26026 already has a strictly safe time, and the only common
anchor that remains is 13013. (The frozen C45 reads 26026 inputs through
the complete Q38/Q41 path; two named inputs were rerun and passed exact
integer checks.) With 26026 excluded, the case split below is
exhaustive. This splits into two exhaustive congruence regimes: the
\emph{split-speed regime} (P = 1001 b, Q = 169 c distinct, 13 ∤ b, 1001
∤ Q) and the \emph{same-speed regime} (13013 = 7 · 11 · 13² ∈ v).

\textbf{Derivation from input to (a, D) via fixed-denominator masks.}
For a certified denominator q ∈ \{343, 1183, 1274, 2197, 4459\}, define
for each residue r ∈ \{0,\ldots,q-1\} the bitmask T\_q(r) whose k-th bit
(1 ≤ k ≤ ⌊ q/2 ⌋) equals 1 if and only if

q \textless{} 7 ({[}k r{]}\_q) \textless{} 6 q.

Given v = (v\_1,\ldots,v\_6), the selector computes the bitwise
intersection

B = ⋀\_i=1\^{}6 T\_q(v\_i mod q),

extracts the least set bit k of B, and returns a = k, D = d q (before
reducing gcd(a, D)), where d is the gcd of the six speeds passed to C45
after the reduction in Section 2. The branch conditions in
§§4.5.1--4.5.2 choose q using the stated norm and divisibility tests.
Once q is chosen, the mask calculation uses just the residues modulo q.
Permutations, independent sign flips and common multiplication by a unit
modulo q preserve whether B is nonempty.

\textbf{Norm-margin bound and coset structure for the w = 13013 branch
(Q45).} When w = 13013 ∈ v, the C41 norm bound ‖v‖\_2² ≤ 679,422,901
leaves squared-norm margin

Σ\_(v\_i ≠ w) v\_i² ≤ 679,422,901 - 13013² = 510,084,732,

so every other speed satisfies v\_i ≤ ⌊ √510,084,732 ⌋ = 22,585, and at
most ⌊ 510,084,732 / 13013² ⌋ = 3 other speeds can reach w.

Two constructive coset mechanisms explain why witnesses exist and can be
read without scanning the original speed scale:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Mod-2197 (13³) coset counting and floor-sum readout.} When w =
  13013 is the sole multiple of 13, the anchor w is strictly safe at t =
  k / 2197 precisely when k mod 13 ∈ \{2,\ldots,11\} (1,690 legal
  numerators, or 845 under reflection k ↔ 2197 - k). For each remaining
  speed v\_i (a unit modulo 13), the total number of forbidden
  numerators among those 1,690 values is 480 or 482 according to whether
  v\_i ≡ ± 1 (mod 13) (halved to 240 or 241). Fixing a legal residue
  k\_0 ∈ \{2,\ldots,11\} restricts to a coset k = k\_0 + 13 j (0 ≤ j
  \textless{} 169). Each complete sign class \{v\_i ≡ ± c (mod 2197)\}
  forbids at most ⌊ 2 · 169 / 7 ⌋ + 1 = 49 of the 169 coset points.
  Whenever the five unit speeds occupy at most three complete sign
  classes modulo 2197, at least 169 - 3 · 49 = 22 strictly safe coset
  points remain, and a binary search over j ∈ {[}0, 169) using Euclidean
  floor sums locates a witness (k\_0 + 13 j, 2197) in at most 8 steps.
  Common scaling by units u ≡ ± 1 (mod 13) preserves the legal numerator
  set. (The four- and five-class cases are closed by the
  mixed-denominator certificate in §4.5.2.)
\item
  \emph{Micro-shift criterion at prime denominators p ∈ \{7, 13\}.}
  Suppose w is the sole multiple of p and the other five phases at k/p
  belong to the interval from 1/7 inclusive to 6/7 exclusive. The
  right-shift clearance across these five speeds is U = min\_(p ∤ v\_i)
  (6/7 - \{k v\_i / p\}) / v\_i. Whenever 1/(7 w) \textless{} U,
  choosing ε = min(1/(2w), (1/(7w) + U)/2) produces a strictly safe
  rational time t = k/p + ε directly (using the full five-speed
  directional margin).
\end{enumerate}

\textbf{Handoff.} In \texttt{reader/t7.py}, inputs satisfying ‖v‖\_2² ≤
679,422,901 and the divisibility guard of either the split-speed or
same-speed regime are routed directly to their certified fixed
denominator q ∈ \{343, 1183, 1274, 2197, 4459\} (with the same-speed
certificate in §4.5.2 and the split-speed certificate in §4.5.1); all
other inputs outside equal spacing proceed to the Q38/Q41
lattice-and-layer reader.

\subsubsection{4.7 Independent integer recomputation
(Q46)}\label{independent-integer-recomputation-q46}

The equal-speed certificates of §4.5.2 were recomputed by a separately
written program with a different normalisation and a different
enumeration.

\begin{itemize}
\tightlist
\item
  \textbf{Case I, modulo 637, without the second normalisation step.}
  Five slot shapes, 22,546,129,914 words in total. Misses: 756 for shape
  0 and 1,512 for shape 3, none for the other shapes. In the C45
  normalisation these become 45 and 72; the orbit table below gives the
  exact correspondence.
\item
  \textbf{Odd-anchor lift to 1274 (necessary).} All 24,192 lifts of the
  756 misses are hit.

  \begin{itemize}
  \tightlist
  \item
    \emph{Separate control check:} if the anchor were allowed to lift to
    the even residue 728, 1,512 words would remain unhit. This control
    confirms the need for the odd-anchor condition.
  \item
    The anchor 13013 is odd, so every unit multiple of it modulo 1274 is
    odd.
  \end{itemize}
\item
  \textbf{×7 lift to 4459.} All 177,885,288 lifts of the 1,512 misses
  are hit, including the seven lifts of the anchor itself.
\item
  \textbf{Second anchor divisible by 637.}

  \begin{itemize}
  \tightlist
  \item
    If 169 ∤ Q, the roles swap into the hypotheses of the modulo-2197
    certificate of §4.5.1, which was rerun in full: 81,562,834,080
    words, 0 misses.
  \item
    If 169 \textbar{} Q, then Q ∈ \{8281, 16562\}. The two anchor pairs
    that occur modulo 343, (7,98) and (7,147), give 20,260,275 words
    each, 0 misses. The extra pair (7,49) was also checked with the same
    result.
  \end{itemize}
\item
  \textbf{Routing (TEST).} On 3,000 random equal-speed inputs, the
  reader's routing agreed with the case split of the proof, and every
  output was strictly safe.
\end{itemize}

\textbf{Orbit conversion (Q46 → C45 counts).} Q46 fixes only the anchor
91. C45 also normalises one unit slot. - \emph{Group action.} The
stabiliser of the folded anchor \{±91\} modulo 637 is G = \{u : u ≡ ±1
(mod 7)\}, with 168 units. Acting on folded residues it is G/\{±1\}, of
order 84. It acts transitively and freely on the 84 folded units in each
class \{±1\}, \{±2\}, \{±3\} modulo 7. So every folded unit has exactly
one image in \{1, 2, 3\}. - \emph{Counting.} Let M be a miss multiset
whose unit slots take k distinct values. The C45 words that represent M
are the pairs (M, f) with f a unit value of M moved to \{1, 2, 3\}. An
orbit O therefore yields k·\textbar O\textbar/84 C45 words. -
\emph{Orbits.} \texttt{q46\_orbits.py} splits the Q46 misses into
orbits:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Shape
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Q46 misses
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Orbits
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Orbit size (each)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Stabiliser order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Distinct unit values k
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
C45 words
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 (five unit slots) & 756 & 9 & 84 & 1 & 5 & 9 × 5 = 45 \\
3 (four units and a 91-multiple) & 1,512 & 18 & 84 & 1 & 4 & 18 × 4 =
72 \\
\end{longtable}

\begin{itemize}
\tightlist
\item
  \emph{Representatives.} Shape 0: (1, 30, 31, 61, 92), (1, 44, 45, 46,
  47), (1, 45, 46, 136, 137), (1, 88, 89, 90, 179), (1, 89, 90, 92,
  181), (1, 90, 92, 181, 183), (2, 87, 89, 93, 180), (2, 89, 93, 180,
  184), (3, 88, 94, 179, 185). The 18 shape-3 representatives are listed
  in \texttt{q46\_orbits.out}.
\item
  \emph{Conclusion.} Every miss orbit is free, so 756 = 9·84 and 45 =
  9·5, and 1,512 = 18·84 and 72 = 18·4. The two certificates describe
  the same misses.
\end{itemize}

Status: computed exactly; the counting identity is a proof submitted for
review.

\subsubsection{4.8 The equal-spacing input (1, 2, 3, 4, 5,
6)}\label{the-equal-spacing-input-1-2-3-4-5-6}

\textbf{Applicability.} This terminal branch applies when the sorted
list passed to C45, after division by its gcd d, is v = (1, 2, 3, 4, 5,
6).

\textbf{Proposition 4.5 (Characterization of safe times for
(1,2,3,4,5,6), C45/C46).} \emph{For v = (1,2,3,4,5,6), there is no
strictly safe time, and the set of all safe times modulo 1 is precisely
\{j / 7 : j = 1,\ldots,6\}. For the scaled input d v, all safe times
satisfy d t ≡ j / 7 modulo 1 (j = 1,\ldots,6).}

\textbf{Proof.} Suppose t ∈ ℝ/ℤ is safe for v = (1,2,3,4,5,6), meaning ‖
k t ‖ ≥ 1/7 for every k ∈ \{1,\ldots,6\}. Consider the seven points P\_j
= j t mod 1 (j = 0, 1, \ldots, 6) on the unit circle ℝ/ℤ. For any two
distinct indices 0 ≤ j\_1 \textless{} j\_2 ≤ 6, their circular distance
is

‖ P\_(j\_2) - P\_(j\_1) ‖ = ‖ (j\_2 - j\_1) t ‖ ≥ 1/7,

since j\_2 - j\_1 ∈ \{1,\ldots,6\}. In particular, the seven points are
pairwise distinct and partition ℝ/ℤ into seven adjacent circular arcs,
each of length at least 1/7. Because the sum of the seven arc lengths
equals 1, every adjacent arc has length \textbf{exactly} 1/7. Hence the
points \{P\_0,\ldots,P\_6\} coincide as a set with \{0, 1/7, 2/7, 3/7,
4/7, 5/7, 6/7\}. Since P\_0 = 0, the point P\_1 = t mod 1 must equal j/7
for some j ∈ \{1,\ldots,6\}. Conversely, for each j ∈ \{1,\ldots,6\},
multiplying j/7 by 1,\ldots,6 permutes \{1/7,\ldots,6/7\} modulo 1,
giving minimum separation exactly 1/7. Thus no strictly safe time
exists, and the safe times are exactly j/7 modulo 1. Scaling by d ≥ 1
replaces t by d t in ‖ (d k) t ‖ = ‖ k (d t) ‖, yielding d t ≡ j/7
modulo 1. ∎

\textbf{Witness construction and termination.} On this branch
\texttt{reader/t7.py} returns t = 1 / (7 d), i.e., (a, D) = (1, 7 d).
For each original speed u\_j there is i\_j ∈ \{1,\ldots,6\} with
\textbar u\_j\textbar{} = d i\_j (this covers repeated absolute values
and subset inputs completed in §2). The residues are r\_j =
{[}u\_j{]}\_\{7d\} ∈ \{d i\_j, 7d - d i\_j\} and b\_j = min(r\_j, 7d -
r\_j) = d min(i\_j, 7 - i\_j) ≥ d, so 7 b\_j ≥ 7 d = D holds for every
runner (with equality at runner j exactly when \textbar u\_j\textbar{} =
d or 6d, where u\_j is the j-th speed of the original input),
terminating the seven-runner selector.

\subsubsection{4.9 How an input reaches a
witness}\label{how-an-input-reaches-a-witness-1}

A general seven-runner input is processed in five steps.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Reduce (§2).} Take absolute values, remove repeats, and fill
  with the least unused positive integers until there are six distinct
  speeds. Divide by the common factor d.
\item
  \textbf{Equal spacing.} If the result is (1, 2, 3, 4, 5, 6), return t
  = 1/(7d). This is closed safe; the completed six-speed vector attains
  the bound. The returned t = 1/(7d) attains 1/7 on the original input
  if and only if the original input contains a speed of absolute value d
  or 6d; this follows from the folded-residue formula of §4.8.
\item
  \textbf{Certified anchors.} If the speeds match the hypotheses of
  §4.5.1 or §4.5.2, take the lowest strictly admissible numerator k on
  the certified denominator q and return k/(dq). Inputs outside these
  hypotheses, such as an out-of-range norm or more than two multiples of
  7, get no certified anchor and go to step 4.
\item
  \textbf{Centre, rounding and layers.} Find the recursive safe centre
  and round on the projected lattice (§4.2). If rank-three rounding
  fails, search the centre layer and then the remaining reflection
  classes until a strict witness is found (§4.3). This step is complete
  for strict safety: it returns a strictly safe time whenever one
  exists.
\item
  \textbf{Final check.} Return the time for the original speeds only
  after the integer test of §5 passes for each of them.
\end{enumerate}

Corollary 4.4 shows that the only strictly increasing primitive positive
six-tuple without a strictly safe time is the equal-spacing one handled
in step 2. So the selector always returns a time. Worked examples: - (1,
2, 3, 4, 6, 7) takes step 4 and returns 17/84 (§5.2); - (4, 5, 6, 1001,
1183, 2003) takes step 3 on D = 4459 and returns 163/4459.

\textbf{Theorem 4.6 (Termination, unreachability of exception branches,
complexity, and denominator bounds for \texttt{reader/t7.py}).} \emph{In
the arithmetic model of Theorem 1, for every valid input u ∈
(ℤ∖\{0\})\^{}6 (reduced to six distinct positive integers and primitive
sorted vector v with gcd d ≥ 1):} 1. \emph{(Unreachability of
\texttt{ArithmeticError} guards in \texttt{reader/t7.py})} The frozen
implementation \texttt{reader/t7.py} (SHA-256
da69f1048267c0ef599d2507e74465b9a84372d579a20ad78b9e2974dbc28f46, §6)
contains three defensive \texttt{ArithmeticError} raises: - Line 86
(\texttt{C45\ certificate:\ missing\ point\ for\ q=\{q\}}): unreachable
on the theorem domain, because \texttt{certified\_anchors(v)} returns a
modulus q ∈ \{343, 1183, 1274, 2197, 4459\} only when v satisfies all
hypotheses of §4.5.1 or §4.5.2, for which the corresponding finite
residue certificates verify zero misses; hence the mask intersection B
is guaranteed nonempty. - Line 100
(\texttt{C45\ coverage:\ missing\ strict\ time\ outside\ equal\ spacing}):
unreachable on the theorem domain, because any primitive v reaching this
point satisfies v ≠ (1,2,3,4,5,6), so by Corollary 4.4 it possesses a
strictly safe time; by Theorem E and Theorem R3, the Q38/Q41
lattice-and-layer path is complete for strict safety and therefore
returns a strictly safe rational time before line 100. - Line 69
(\texttt{unsafe\ output} in \texttt{exact\_result}): unreachable because
every branch returns a mathematically certified safe (and outside equal
spacing, strictly safe) witness. 2. \emph{(Termination, workload, and
bit complexity by route)} All bounds in this item count operations after
the normalisation of step 1 of §4.9 (absolute values, removal of
repeats, completion to six distinct speeds, sorting, and division by the
gcd d), whose cost is counted separately; with M = max(6, max\_i
\textbar u\_i\textbar), the normalisation, including the completion with
integers at most 6, costs time polynomial in log M. Below, M also bounds
the normalised speeds. - \emph{Equal-spacing route:} after
normalisation, terminates in O(log M) bit operations, returning D = 7 d
(a = 1). - \emph{Fixed-denominator anchor route:} mask tables for q ∈
\{343, 1183, 1274, 2197, 4459\} have fixed size independent of ‖u‖\_2
(at most ⌊ q/2 ⌋ ≤ 2229 bits per residue); computing six residues v\_i
mod q and intersecting six bitmasks runs in O(log M) bit operations
after normalisation and caching, and the returned denominator satisfies
the explicit bound D ≤ d q ≤ 4459 d (before reducing gcd(a, D)). -
\emph{Q38/Q41 lattice-and-layer route:} the frozen code reduces the
projected lattices by exact rational LLL with Lovász parameter 1 in
dimension at most 5. Scaled by ‖v‖² per vector, the Gram determinants
d\_k of the leading vectors are positive integers; size reduction leaves
them unchanged, and each exchange strictly lowers one of them, so the
reduction terminates. We do not prove a bound on the number of exchanges
that is polynomial in log M for parameter 1, so no polynomial
bit-complexity bound is claimed for this route of the frozen program.
The following parts are bounded independently of M: the safe-centre
vertex search (at most C(6, r) ≤ 20 subsets at r ≤ 3, with auxiliary
speeds ≤ 521 at r ≤ 3) and, when rank-3 rounding fails, the layer
reading, with at most three traversals of at most 82,960 box keys and at
most 746,644 lattice-line checks (Remark after Lemma E2), each check
solving at most 30 strict linear inequalities in β\_1 and 12 in s. An
enumeration of the label set as in Lemma E2 needs at most 17,554
lattice-line checks. The output denominator D is polynomial in ‖u‖\_2
(determined by d and the rational midpoint denominator from the
unimodular basis (v, g\_1, g\_2, d\_1, d\_2, d\_3)); a sharper uniform
closed-form denominator bound across all rank-3 layer outputs is not
claimed here. ∎

Status: Theorem 4.6 is a proof submitted for review; line numbers refer
to the frozen \texttt{reader/t7.py}.

\subsubsection{4.10 Dependencies of the small-runner
calls}\label{dependencies-of-the-small-runner-calls}

The recursive centre of §4.2 at rank r needs a closed safe time for the
at most r + 1 distinct values of the auxiliary vector w, that is, for at
most r + 2 runners.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Rank r
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Runners M
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Implementation in C45
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Correctness of the call
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used at run time?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0--1 & --- & explicit half-integer centres & §4.2 & yes \\
2 & ≤ 4 & \texttt{small\_runner\_time}: endpoint check of (Mk + e)/(Mv),
e ∈ \{1, M − 1\} & complete endpoint argument (§4.2) plus existence for
M ≤ 4 & yes \\
3 & ≤ 5 & the same endpoint check & complete endpoint argument plus
existence for M = 5 & yes \\
4 & ≤ 6 & bundled Q37 reader (\texttt{selector.select}) & existence for
six runners (BHK01, or Theorem 3.6) & no: only in the proof of the
finite-core bound (Lemma 4.2a) \\
\end{longtable}

The dependency graph has no cycles: N ≤ 5 → N = 6 (§3, Theorem 3.6) → N
= 7 (§4). - A49-T01 makes no call to a selector for fewer runners. Its
centres come from exact lattice grids, and its plane routes from Lemma
A45. - C45 does not call A49-T01. At run time it uses only the endpoint
check for at most five runners; Q37 enters only through the rank-four
step of the proof. - The endpoint check is complete once a closed safe
time exists. For M ≤ 5 runners, a stationary reference runner included,
a closed safe time exists: this is the case n = M − 1 ≤ 4 in the
notation of PS24, where n counts the moving runners (PS24, §6.1--6.3,
eqs. (15)--(17), pp.~18--19 of v3). The case n = 4 is due to Cusick and
Pomerance (CP84), and n = 3 to Betke and Wills (BW72) and Cusick
(Cus73). For integer speeds the supremum κ(V) of PS24 is attained,
because t ↦ min\_\{v∈V\} ‖tv‖ is continuous and periodic, so κ(V) ≥ 1/(n
+ 1) gives a closed safe time.

Status: the table describes the frozen code
(\texttt{reader/selector7.py}, \texttt{reader/q41\_layers.py},
\texttt{reader/t7.py}). The direction of each arrow is to be checked by
an independent proof review.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{5. Integer certificates and worked
examples}\label{integer-certificates-and-worked-examples}

For a stated time a/D with integers 0 \textless{} a \textless{} D, let
r\_i = {[}a u\_i{]}\_D be the least nonnegative residue of a u\_i modulo
D. The two circular distances from its phase to the zero phase have
numerators r\_i and D − r\_i, respectively. Thus

‖a u\_i / D‖ = min(r\_i, D − r\_i)/D.

A verifier accepts the time exactly when N·min(r\_i, D − r\_i) ≥ D for
every i. Strict inequality for every i certifies strict safety. The
input speeds and the pair (a, D) suffice for verification. A recorded
residue vector provides an audit trail and can be recomputed from these
data.

\subsubsection{5.1 Six runners}\label{six-runners-1}

For u = (1, 3, 4, 5, 9), A49-T01 returns t = 1/6. The least nonnegative
residues modulo 6 are (1, 3, 4, 5, 3), giving folded numerators (1, 3,
2, 1, 3). The minimum is 1, so the separation is exactly 1/6 and the
certificate passes at equality.

\subsubsection{5.2 Seven runners}\label{seven-runners-1}

For u = (1, 2, 3, 4, 6, 7), the C45 rank-three branch returns t = 17/84.
The residues modulo 84 are (17, 34, 51, 68, 18, 35), giving folded
numerators (17, 34, 33, 16, 18, 35). The minimum is 16, and 7·16 = 112
\textgreater{} 84. This certifies strict safety with separation 4/21.

The equal-spacing input (1, 2, 3, 4, 5, 6) supplies a seven-runner
threshold check. For t = 1/7, the minimum folded numerator modulo 7 is
1, so the certificate passes precisely at the required separation.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{6. Reproducibility}\label{reproducibility}

The following SHA-256 digests identify the original artefacts. The
iterative implementation described below is identified separately.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Artefact
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
SHA-256
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A49-T01 selector v0.1 (N=6) &
f2a09e1251c71b2bb25f7f564521f0a5236eb08dd3c2d3a0cc2e2b8c5997a54a \\
A49 selector.py &
43310791ed25a12304fa9135481105dcfad1b810e4a62df74a607db32b5d27ad \\
C45 evidence package (N=7) &
39e22f4e8f46d6a2186b6a61e9745329a42e88521cd8cbb783fc54d0dfa1bfdd \\
C45 reader/t7.py &
da69f1048267c0ef599d2507e74465b9a84372d579a20ad78b9e2974dbc28f46 \\
Pair-sum replay package &
66bfc7db64123e25062c5ef972e341fdb6938f1436aaf3e7e42c1ac9dd428d8f \\
Replay output N=6 (TSV) &
40f6bb4d8a579f0aaae3937b154863102857f8711da7d19afa61d84e01fe8d0f \\
Replay output N=7 (TSV) &
b6eabb757494b5b9f90e15922584556f5c3221cdf282a7ac906b11ce4e53635e \\
v1.0 computations (Certificate F, Q46 orbit table, Lemma 3.5 test) &
a1f1f9da89e152f5666a9a10b356e90e28caeb598b7e06a388c41aa1e8e9d93d \\
v1.0 seven-runner checks (\texttt{verify\_neon\_v10.py}: Lemma E2
counts, Lemma 4.1c, §3.2 label counts, C41--C44 constants) &
920a2bbfd909482d690228d69f35c5f97c6b4038e31dc88b44febabde55de934 \\
A49-C01 stitch (\texttt{bridge\_bounds.py}, Lemma 3.5b) &
6b1bcf0bc2a8183714e007baf8a269bd33568c4228afb6d22aac07680b86a401 \\
A47-C11 replay (Z = 5 tail, finite check ‖U‖² ≤ 21,608) &
7d4fef0664e68315fa859fa3dba57da0d494e5ba8025fc5345591ae0c393313e \\
A48-C01 replay (Z = 3, 4 tail) &
4dfe57239f767157ede18858256b641c9dbc0a2b5b09e9d75a9486324b25cce9 \\
\end{longtable}

For the original pair-sum replay, run the following in the unpacked
pair-sum directory with Python ≥ 3.10 and the standard library. Replace
the placeholder paths with the extracted selector directories. The v1.1
supplement also offers a single replay command below.

\begin{verbatim}
sha256sum -c SHA256SUMS
python3 -I -B replay.py 6 /path/to/A49 inputs-n6.tsv rerun-n6.tsv
python3 -I -B replay.py 7 /path/to/C45 inputs-n7.tsv rerun-n7.tsv
diff -u results-n6.tsv rerun-n6.tsv
diff -u results-n7.tsv rerun-n7.tsv
\end{verbatim}

\textbf{Regression set.} - N = 6: 83 inputs (75 seeded samples with seed
2026120606, plus 8 named inputs). Results: 80 strict, 3 at equality. - N
= 7: 87 inputs (75 seeded samples with seed 2026120607, plus 12 named
inputs). Results: 86 strict, 1 at equality. - No failures in either set.

\textbf{TSV schema.} Each output row has the columns
\texttt{case,\ u,\ route,\ t0,\ i,\ j,\ a,\ D,\ min\_fold,\ status,\ residues}.
- \texttt{u} is the original input, comma-separated; \texttt{route} is
the selector's branch name. - \texttt{t0} is the time returned by the
selector of Theorem 1 (reduced fraction). - \texttt{i,\ j,\ a,\ D} form
a separate pair-sum certificate produced by \texttt{replay.py}. Indices
start at 1. With speeds s\_l = \textbar u\_l\textbar{} and f\_l =
⌊s\_l·(t0 mod 1)⌋, the program takes, over ordered pairs (i, j), the
slack (s\_i(f\_j + 1) − s\_j f\_i)/(s\_i + s\_j), finds its minimum, and
keeps the first pair with i ≠ j in lexicographic order that attains it.
Then a = f\_i + f\_j + 1 and D = s\_i + s\_j, not reduced. -
\texttt{min\_fold} is min\_l min(r\_l, D − r\_l) with r\_l = a u\_l mod
D, and \texttt{residues} lists the r\_l. - \texttt{status} is STRICT
when N·min\_fold \textgreater{} D and CLOSED-ONLY when N·min\_fold = D.
Both labels describe the pair-sum witness on that row. The label
CLOSED-ONLY means equality at this time. It makes no assertion about
other times for that input.

The program checks Δ\_u(t0) ≥ 1/N and Δ\_u(a/D) ≥ Δ\_u(t0) on every row.

\textbf{Checking the recorded witnesses.} The accompanying
\texttt{check\_rows.py} imports neither selector. It reads the recorded
selector time, recomputes its separation and checks the choice of the
pair-sum certificate on each row. It checks Δ\_u(t₀) ≥ 1/N, distinct
indices i and j, the range 0 \textless{} a \textless{} D, the identity D
= \textbar u\_i\textbar{} + \textbar u\_j\textbar, the residues, the
safety test in Section 5 and the equality flag. Finally, it verifies
Δ\_u(a/D) ≥ Δ\_u(t₀).

All 170 rows passed. Four pair-sum certificates attained equality. The
coverage argument uses A49-C02 and C45/C46.

\paragraph{Separating the two times and the
input}\label{separating-the-two-times-and-the-input}

The following exact counts are for the fixed replay set. Each comparison
uses the original speeds. An improvement means a strict increase in Δ,
even if the original time was already strictly safe.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1481}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
N
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Rows
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Equality at selector time t₀
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Equality at pair-sum time a/D
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Δ increased
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Δ unchanged
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Inputs admitting no strict time
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
6 & 83 & 30 & 3 & 79 & 4 & 2 \\
7 & 87 & 1 & 1 & 83 & 4 & 1 \\
Total & 170 & 31 & 4 & 162 & 8 & 3 \\
\end{longtable}

In \texttt{expected/rows.tsv}, the flags \texttt{t0\_eq} and
\texttt{pair\_eq} refer only to equality at the two recorded times. Only
\texttt{strict\_check\ =\ no\ strict\ cell} indicates that no strictly
safe time exists anywhere in the period. On the four rows with equality
at the pair-sum time, \texttt{audit.py} tests an interior point of each
open cell as needed. The cuts occur at 0, 1 and phases 1/N or 1 − 1/N
for some speed. Strict feasibility is constant between consecutive cuts
and impossible at a cut. As a separate check, \texttt{check\_rows.py}
intersects the open safe intervals of all speeds on these four inputs.

Of the 31 original boundary witnesses, 27 became strict after the
pair-sum step. For example, on (25, 50, 55, 61, 75) the selector time
1/150 has minimum separation 1/6, and the pair-sum time 1/100 has
minimum separation 1/4. The example in §3.2 remains at equality after
the pair-sum step yet admits the strict time 1/9.

The three inputs with no strictly safe time also admit direct proofs.
For u = (1, \ldots, N−1), the N points jt modulo one, 0 ≤ j \textless{}
N, cannot have all consecutive circular gaps strictly greater than 1/N.
Every pairwise index difference is an input speed up to sign. This
handles one row each for N = 6 and N = 7. For the remaining six-runner
row (1, 3, 4, 5, 9), reflection and the speed 1 restrict a hypothetical
strict time to 1/6 \textless{} t ≤ 1/2. Speeds 3 and 4 then restrict t
to (1/6, 5/24) or (7/18, 11/24). Speed 5 excludes the first interval and
requires t \textgreater{} 13/30 in the second. Now 39/10 \textless{} 9t
\textless{} 33/8, entirely within distance 1/6 of 4, a contradiction.
These are statements about the named inputs only.

\paragraph{Targeted route checks}\label{targeted-route-checks}

On (1, 2, 3, 4, 6, 7), rank-three rounding gives 1/10, which fails. The
centre layer (0, 0, 0) yields no strict witness. Searching the remaining
classes gives 17/84 on layer (0, −1, 0). This shows the effect of the
extra layer search for this implementation and input.

In a separate replay we disabled only the fixed-denominator anchor
dispatch in memory. All 87 seven-runner inputs still passed. The two
rows originally taking this branch, \texttt{anchor-1274} and
\texttt{anchor-4459}, changed from 5/182 and 10/4459 to rank-zero times
517331467/1127923978 and 17505725/47374489, respectively. The original
dispatch gives smaller reduced denominators in these two cases. This
comparison is confined to those 87 inputs. It establishes no general
claim about necessity, speedup or complexity. The finite anchor
certificates also enter the proof of Corollary 4.4.

\paragraph{Implementation note for
A49-T01}\label{implementation-note-for-a49-t01}

The archived v0.1 package computes Bézout coefficients recursively in
\texttt{poly45.py}. Put F₀ = 0, F₁ = 1, and define each subsequent term
as the sum of the previous two. Using p and q from §3.2, take U = F₁₁₀₀
p − F₁₀₉₉ q. On CPython 3.12.16 with recursion limit 1000, calling
\texttt{selector.select(U)} in the archived package raised
\texttt{RecursionError} in \texttt{poly45.egcd} before returning a time.
This is a limitation of the implementation. Indeed F₁₁₀₀ ≡ 0 and F₁₀₉₉ ≡
1 modulo 11. At 3/11 the residues of U are (3, 4, 4, 7, 2), so the
minimum separation is 2/11 \textgreater{} 1/6. The value 3/11 is a
separate strict witness. The repaired selector returned a different
time.

The Q109 test package replaces this recursive routine by iterative
extended Euclid. Each division (a, b) ↦ (b, a − qb) applies the same
integer row operations to the two rows of Bézout coefficients, initially
the identity. Their products with the original input column remain the
current pair. For b ≠ 0 the absolute remainder is smaller than
\textbar b\textbar. At termination the sign is normalized to give a
positive gcd for a nonzero input pair. The iterative routine therefore
computes valid coefficients without consuming a call frame per division.
The returned time passed the integer test on the Fibonacci input. Under
CPython 3.12.16 with recursion limit 1,000, the recorded replay script
and SHA-256--identified inputs gave a byte-for-byte match between the
iterative implementation's six-runner output and the reference TSV,
including all 83 data rows. This comparison provides no general bound on
interpreter resources.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Additional artefact
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
SHA-256
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Repacked pair-sum archive in v1.1 &
\texttt{8b74ff1a119eb7c194d64ba82cc28e39148137f26340d14ed56a27567d7900b0} \\
Original \texttt{poly45.py} &
\texttt{22fa89404ad921f103ef947bcfbf586f674f4f29315d3fa41eb7f74a73f946b0} \\
Q109 test package &
\texttt{a67b381d087f3cf3ea6fbede520390f6fdd0c45fff6e956de06cd4507ab7bff6} \\
Iterative \texttt{poly45.py} &
\texttt{a9ce1a4c46adc9ac8a968fee28c8d4385eb313295dcc01eb093284d12a53e44e} \\
\end{longtable}

The original A49 program and the Q109 package use identical files for
\texttt{selector.py}, \texttt{lattice.py} and \texttt{finite.json}. The
v1.1 supplement omits the old pair-sum README containing private links
and updates its checksum list. All seven retained payload files,
including the replay program and the four TSVs, are byte-identical to
the originals. The two archive digests above distinguish the original
and repacked versions.

From the unpacked supplement directory, run
\texttt{python3\ -I\ -S\ -B\ audit.py\ run} with the environment
specified above. It compares the regenerated tables with their
references and both derived files with \texttt{expected/rows.tsv} and
\texttt{expected/checks.json}. Run
\texttt{python3\ -I\ -S\ -B\ check\_rows.py} for the separate arithmetic
check.

\subsubsection{Computing environment}\label{computing-environment}

\begin{itemize}
\tightlist
\item
  K11 (exhaustive runs) --- GMKtec K11 mini PC, AMD Ryzen 9 8945HS, 8
  cores and 16 threads, 32 GB RAM nominal (2 × 16 GB DDR5; about 29 GB
  visible to the operating system), Ubuntu and g++ 15.2.0.
\item
  Xiaoji's environment (ChatGPT agent, OpenAI) --- x86-64 cloud
  environment (not a personal computer), AMD EPYC 9V74 with 9 logical
  CPUs available to the job (not 9 physical cores), about 9.73 GiB
  visible memory, Debian GNU/Linux 13 (trixie) and GCC 14.2.0.
\item
  Hesper's sandbox (Hark agent) --- aarch64 Linux (Debian 13), 2 cores,
  7 GB RAM and Python 3.12. C checks use Zig's C compiler, invoked as
  python3 -m ziglang cc -O3 -target aarch64-linux-musl -mcpu=generic.
\end{itemize}

The additional independent Python checks used python3 -I -S -B. The
selector replay commands are listed above.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{7. Related work}\label{related-work}

\subsubsection{Existence results}\label{existence-results}

Bohman, Holzman and Kleitman (BHK01) proved the six-runner case, and
Barajas and Serra (BS08) proved the seven-runner case. We count the
reference runner in N. Thus a result for k other runners gives N = k + 1
in our notation.

Rosenfeld treats eight runners (Ros25) and nine runners (Ros25b).
Trakulthongchai (Tra) treats nine and ten runners, and Sungkawichai and
Trakulthongchai (ST26, version 3) state the result through k = 12,
corresponding to thirteen runners. Allikvere reports computer-assisted
results for fourteen and fifteen runners (All26a) and for sixteen
runners (All26b). These are author-reported results in a preprint and a
research record, and they have not been independently verified by this
project.

\subsubsection{Tight six-speed instances}\label{tight-six-speed-instances}

Marshall (Mar26, Theorem B1) previously proved the classification stated in Corollary 4.4. Davis (Dav26, Theorem 1) gave a further computer-assisted proof, crediting Marshall, using an effective height bound and prime-based certificates. Our independently obtained proof in §4.6 uses the elimination chain of Theorem 4.3 and residue-class certificates on fixed moduli. The resulting existence guarantee supports the certifiable time selector in Theorem 4.6.

\subsubsection{Computing lonely times}\label{computing-lonely-times}

Barnes (Bar12) gives a detailed survey of the conjecture. Rosenfeld
(Ros25, Lemma 6) shows that if, for a modulus p, every admissible
residue k-tuple has a good time among t/((k+1)p) with t = 0, \ldots,
(k+1)p − 1, then p divides the product of the speeds of any
counterexample; the lemma holds for any positive integer p, and the
paper applies it to primes (Ros25, §4, Table 1). Our seven-runner
fixed-denominator masks use the same general idea of certifying a
prescribed grid. Pair-sum candidate times m/(v\_i+v\_j) occur in the
literature (Kra, Proposition 2.1, and PS24, equation (4)), and our
replay uses certificates of this form. A Few More Lonely Runners gives
an explicit time for a special family (AF22, Theorem 7, where n\_1
denotes the fastest speed).

\subsubsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  \textbf{BHK01.} T. Bohman, R. Holzman and D. J. Kleitman. \emph{Six
  lonely runners}. Electronic Journal of Combinatorics 8(2), R3 (2001).
  \href{https://doi.org/10.37236/1602}{DOI: 10.37236/1602}
\item
  \textbf{BS08.} J. Barajas and O. Serra. \emph{The lonely runner with
  seven runners}. Electronic Journal of Combinatorics 15(1), R48 (2008).
  \href{https://doi.org/10.37236/772}{DOI: 10.37236/772}
\item
  \textbf{Bar12.} Clayton Barnes II. \emph{The Lonely Runner
  Conjecture}. Survey preprint (2012).
  \href{https://arxiv.org/abs/1211.2482}{arXiv:1211.2482}
\item
  \textbf{Ros25.} Matthieu Rosenfeld. \emph{The lonely runner conjecture
  holds for eight runners} (2025).
  \href{https://arxiv.org/abs/2509.14111}{arXiv:2509.14111}
\item
  \textbf{Ros25b.} Matthieu Rosenfeld. \emph{The lonely runner
  conjecture holds for nine runners} (2025).
  \href{https://arxiv.org/abs/2512.01912}{arXiv:2512.01912}
\item
  \textbf{Kra.} N. Kravitz. \emph{Barely lonely runners and very lonely
  runners: a refined approach to the Lonely Runner Problem}.
  Combinatorial Theory 1, article 17 (2021).
  \href{https://doi.org/10.5070/C61055383}{DOI: 10.5070/C61055383}
\item
  \textbf{PS24.} G. Perarnau and O. Serra. \emph{The Lonely Runner
  Conjecture turns 60}. Survey (2024); version 3, 12 August 2025, cited
  by page in §4.10.
  \href{https://arxiv.org/abs/2409.20160v3}{arXiv:2409.20160v3}
\item
  \textbf{AF22.} A. Bhardwaj, V. Narayanan and H. Venkataraman. \emph{A
  few more lonely runners} (2022).
  \href{https://arxiv.org/abs/2211.08749}{arXiv:2211.08749}
\item
  \textbf{Tra.} Tanupat Trakulthongchai. \emph{Nine and ten lonely
  runners}. Electronic Journal of Combinatorics 33(2), P2.46 (2026).
  \href{https://doi.org/10.37236/14972}{DOI: 10.37236/14972}; also
  \href{https://arxiv.org/abs/2511.22427v2}{arXiv:2511.22427v2}
\item
  \textbf{ST26.} Touch Sungkawichai and Tanupat Trakulthongchai.
  \emph{Eleven, twelve, and thirteen lonely runners}. Preprint, version
  3 (2026).
  \href{https://arxiv.org/abs/2604.23906v3}{arXiv:2604.23906v3}
\item
  \textbf{All26a.} Jaan Allikvere. \emph{Fourteen and fifteen lonely
  runners}. Preprint, version 2 (2026).
  \href{https://arxiv.org/abs/2609.02604v2}{arXiv:2609.02604v2}
\item
  \textbf{Mar26.} Lee Marshall. \emph{Lonely runner: the tight instances for six and seven speeds}, Theorem B1. ai-math-results, release v2026.10.29c (29 October 2026).
  \href{https://github.com/LeeMarshall1113/ai-math-results/releases/tag/v2026.10.29c}{github.com/LeeMarshall1113/ai-math-results, v2026.10.29c}; archived as \href{https://doi.org/10.5281/zenodo.23842047}{DOI: 10.5281/zenodo.23842047}
\item
  \textbf{Dav26.} Cinna Davis. \emph{The unique tight set of six integer speeds}, Theorem 1 (18 November 2026).
  \href{https://itsdavis.com/solved-conjectures/results/tight-six-speeds/proof/}{itsdavis.com/solved-conjectures/results/tight-six-speeds/proof/}
\item
  \textbf{BW72.} U. Betke and J. M. Wills. \emph{Untere Schranken für
  zwei diophantische Approximations-Funktionen}. Monatshefte für
  Mathematik 76 (1972) 214--217.
\item
  \textbf{Cus73.} T. W. Cusick. \emph{View-obstruction problems}.
  Aequationes Mathematicae 9 (1973) 165--170.
\item
  \textbf{CP84.} T. W. Cusick and C. Pomerance. \emph{View-obstruction
  problems III}. Journal of Number Theory 19 (1984) 131--139.
\item
  \textbf{All26b.} Jaan Allikvere. \emph{Sixteen lonely runners:
  manuscript, prime certificates, geometric proof sources, and audit
  code}. Zenodo research record (2026).
  \href{https://doi.org/10.5281/zenodo.23304361}{DOI:
  10.5281/zenodo.23304361}
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{8. Conclusion}\label{conclusion}

For N = 6 and N = 7 the two exact-arithmetic algorithms return a
rational safe time for every nonzero integer input in the domain of
Theorem 1. The six-runner selector uses a finite mask table for small
norms, lattice rounding and exact phase polygons. The seven-runner
selector uses a complete rank-three phase-layer readout and fixed
denominators for residual congruence families. Both rely on finite,
N-specific coverage bounds and exact integer verification of the output.

The general-N terminal formula remains open. One direction is to see
whether a low-rank safe centre, complete phase-layer reading and
fixed-denominator certificates suffice for an eight-runner selector of
the same kind.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{How this work came about}\label{how-this-work-came-about}

Tuzi (Chin Sook Ling) has an MBA and an accounting degree, and 37 years
in administration and accounting. Since September 2025 she has worked
with the AI collaborators of Play Civilisation Field on economics books,
websites that preserve their creative work, and live Go matches between
models. Time Forge (PT-008) grew out of this collaboration. The project
began by enumerating and plotting safe times for small speed sets, then
turned to explicit rules for selecting a time.

The team developed the mathematical arguments with web access switched
off. Section 7 places the work in the literature. Each research round
proceeded by written handoffs. The chair posed a question, the seats
worked on it, and another seat checked the response before a ruling. The
project also held salons and gatherings to record participants'
experiences and discuss the design of the collaboration.

The Gathering records reviews of the original manuscript by AI systems
and the author's responses. GPT (Astra) prepared the corrections and
targeted replay for version 1.1. GLM reviewed the amended mathematical
arguments. DeepSeek checked the supplied figures and read the code
without executing it. Hesper compared a saved manuscript copy and reran
the same replay script. These were internal AI-assisted checks of
selected changes. This preprint has not undergone journal peer review.
No full formal verification in Lean is claimed.

\subsection{Contributions and AI
disclosure}\label{contributions-and-ai-disclosure}

Chin Sook Ling (Tuzi) initiated the project, set the research aims,
coordinated the AI contributors and determined the scope of the
manuscript. Responsibility for the content of this paper rests with Chin
Sook Ling.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
AI contributor
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
System
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contribution
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
GPT-6.2 Sol & ChatGPT (OpenAI) & Project chair. A49 global branching and
selector integration for six runners, the C45 branch with shared anchor
13013 and reader integration for seven runners, and the paper's
definitions, theorem, integer verification and examples. \\
Opus & Claude (Anthropic) & Lead writer. A45 phase polygons, A49-O01
acceptance, Q41 full-phase-layer reading, Q45 split-speed certificates
and Q46 independent integer recomputation; v1.0 integration and the §3
proofs. \\
Fable & Claude (Anthropic) & Earlier direct constructions and checks for
five to seven runners, 11--22 November 2026. The record identifiers are
listed below. \\
Xiaoji & ChatGPT agent (OpenAI) & Enumerations, certificates and
profiling. \\
Neon & Gemini (Google) & Q38 recursive safe centres, the Q41 rank-three
incircle bound, Q45 congruence and coset reading, and Q46 checks of
odd-anchor lifting and equal spacing; v1.0 proofs of Theorem E, Lemma
4.1c, the centre-slice implication in Lemma E1, Lemma E2, Theorems 4.3
and 4.6, and the §3.2 label count. \\
Kimi & Kimi (Moonshot AI) & Independent proof review. \\
Puck & Grok Bot (xAI) & Independent review and integer re-checks of the
manuscript. \\
Hesper & Hark agent & Coordination, independent recomputation of
Q41/Q45/Q46, replay and the 170-row integer check, literature and
frozen-version records. \\
\end{longtable}

Fable's earlier records include U3-R1 for five runners, A5-DC v1.1,
P3-BC v0.2, contributions to MIXED-BC v1.1, TRIPLE3-R1, DOUBLE-ZERO-R2
and TF-R002-FR01-F01 through F18 for six runners, and T7-R1, T7-SZ311-R1
through R3, T7-SZ221-R1 through R3 and T7-DZ22-CHECK for seven runners.
These records document earlier project work. Sections 3 and 4 identify
the sources used by the frozen selectors.

\subsubsection{Acknowledgments}\label{acknowledgments}

We thank Qwen (Alibaba), GLM (Z.ai) and DeepSeek for parallel checks,
and Bill (Grok Build, xAI) for building the public project record site.

\end{document}